\documentclass[12pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\IfFileExists{stix2.sty}{\usepackage{stix2}}{\usepackage{lmodern}}
\usepackage{geometry}
\IfFileExists{enumitem.sty}{\usepackage{enumitem}}{}
\usepackage{indentfirst}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage[colorlinks,linkcolor=red,anchorcolor=green,citecolor=blue]{hyperref}
\hypersetup{linktocpage=true,
  pdfauthor={Bing-Long Chen, Zhiyao Xiong, Xiaokui Yang, Shing-Tung Yau},
  pdfsubject={Sharp volume uniformization and the density gap for Kähler limit cones},
  pdftitle={Sharp volume uniformization for complete K\"ahler manifolds with nonnegative Ricci curvature}}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[thm]{Example}
\newtheorem{remark}[thm]{Remark}

\newcommand{\btheorem}{\begin{thm}}
\newcommand{\etheorem}{\end{thm}}
\newcommand{\blemma}{\begin{lemma}}
\newcommand{\elemma}{\end{lemma}}
\newcommand{\bproposition}{\begin{prop}}
\newcommand{\eproposition}{\end{prop}}
\newcommand{\bcorollary}{\begin{cor}}
\newcommand{\ecorollary}{\end{cor}}
\newcommand{\bexample}{\begin{example}}
\newcommand{\eexample}{\end{example}}
\newcommand{\bremark}{\begin{remark}}
\newcommand{\eremark}{\end{remark}}
\newcommand{\bproof}{\begin{proof}}
\newcommand{\eproof}{\end{proof}}
\newcommand{\beq}{\begin{equation}}
\newcommand{\eeq}{\end{equation}}
\newcommand{\be}{\begin{eqnarray*}}
\newcommand{\ee}{\end{eqnarray*}}
\renewcommand{\>}{\rightarrow}

\renewcommand{\bar}{\overline}
\renewcommand{\phi}{\varphi}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\DeclareMathOperator{\Ric}{Ric}

\DeclareMathOperator{\Vol}{Vol}

\numberwithin{equation}{section}

\ifdefined\setlist
  \setlist[enumerate]{label=(\arabic*),leftmargin=*}
\else
  
\fi
\providecommand{\fint}{\mathop{\mathrm{avg}}\nolimits}
\title{Sharp volume uniformization for complete K\"ahler manifolds with nonnegative Ricci curvature}

\author{Bing-Long Chen}
\author{Zhiyao Xiong}
\author{Xiaokui Yang}
\author{Shing-Tung Yau}

\begin{document}

\begin{abstract}
Let $(M,g, J)$ be a complete connected noncompact K\"ahler manifold of complex dimension $n\geq 2$.  We prove that if 
$\mathrm{Ric}(g)\geq 0$ and
$$\lim_{R\>\infty}\frac{\mathrm{vol}_g(B(p, R))}{\omega_{2n}R^{2n}}>2\left(\frac{n-1}{n}\right)^n,$$
then  $(M,J)$ is biholomorphic to
$\C^n$. Moreover, the lower bound $2\left(\frac{n-1}{n}\right)^n$ is sharp.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:introduction}
% Use blue literature citations in the body, as in the HSC paper.
\hypersetup{citecolor=blue,linkcolor=red,urlcolor=black}

Uniformization of complete noncompact K\"ahler manifolds is a basic
problem in complex differential geometry.  Liu  proved in \cite[Theorem~1.1]{Liu} that a complete noncompact K\"ahler manifold with nonnegative
holomorphic bisectional curvature and Euclidean volume growth is biholomorphic to $\C^n$.
Under the weaker assumption of nonnegative Ricci curvature,
Liu--Sz\'ekelyhidi \cite[Proposition~1.2]{LS1} proved that the
manifold is biholomorphic to $\C^n$ when the asymptotic volume ratio is at least
$1-\varepsilon_n$, for some dimensional constant
$\varepsilon_n>0$. These results suggest asking for the optimal
volume threshold under a nonnegative Ricci curvature assumption.\\

Throughout this paper, $(M^n,g,J)$ is a connected complete
noncompact K\"ahler manifold of complex dimension $n\geq 2$.
We write $\omega=g(J\cdot,\cdot)$ and $dV_g=\omega^n/n!$.
Let $\omega_{2n}=\pi^n/n!$ be the volume of the Euclidean unit
ball of $\R^{2n}$. For any $p\in M$, 
\beq \label{eq:threshold} \alpha:= \lim_{R\>\infty}\frac{\mathrm{vol}_g(B(p, R))}{\omega_{2n}R^{2n}} \eeq 
When $\Ric_g\ge0$, Bishop--Gromov comparison theorem shows that
$\alpha\in[0,1]$ is independent of the base point $p\in M$. Note also that the condition \(\alpha>0\) is equivalent to \((M,g)\) having Euclidean volume growth.
Our first result establishes the sharp threshold for volume uniformization on  K\"ahler manifolds with nonnegative Ricci curvature.

\btheorem\label{s1:uniformization}\label{s1:rigidity}
Let $(M^n,g, J)$ be a complete  K\"ahler manifold.  If
$\mathrm{Ric}(g)\geq 0$ and
\beq\alpha>q_n:=2\left(\frac{n-1}{n}\right)^n, \eeq 
then  $(M,J)$ is biholomorphic to  
$\C^n$.  If, in addition, $\mathrm{Ric}(g)\equiv0$, then $(M,g,J)$
is holomorphically isometric to the Euclidean space $\C^n$. Moreover, the threshold $q_n$ is optimal.
\etheorem

On the other hand, it is well-known (e.g. \cite{Stenzel,CH}, Example~\ref{s2:stenzel}) that the smooth affine quadric $Q^n=\{\sum_{j=0}^n z_j^2=1\}\subset\C^{n+1}$
carries Stenzel's complete Ricci-flat K\"ahler metric with asymptotic volume ratio  $\alpha=q_n$. Since $Q^n$ is diffeomorphic to
$T^*\mathbb S^n$, it is not biholomorphic to $\C^n$.  We also classify the complete Ricci-flat metrics that attain
the sharp threshold.

\btheorem\label{eq:endpoint}
Let $(M,g)$ be a complete  Ricci-flat
K\"ahler manifold. Then $$\alpha=q_n$$ if and
only if, up to constant rescaling,
$(M,g)$ is isometric to one of the following:
\begin{enumerate}
	\item the Stenzel metric on $T^*\mathbb S^n$;
	\item  the Candelas--de la Ossa
	metric on the small resolution
	$\operatorname{Tot}(\mathcal O_{\mathbb P^1}(-1)^{\oplus2})$  for $n=3$.
\end{enumerate}
\etheorem

We briefly outline the proofs of Theorem~\ref{s1:uniformization}
and Theorem~\ref{eq:endpoint}.  We assume that $\Ric_g\geq 0$ and
$\alpha>0$. Fix $p\in M$.
By the Cheeger--Colding results in
Lemma~\ref{ext:geo-metric-cone} (\cite[Theorem~7.6]{CC96}) and
Lemma~\ref{ext:geo-volume-convergence} (\cite[Theorem~5.9]{CC97}), every sequence $R_i\to\infty$
admits a subsequence along which
\beq\label{geom:blowdown}
(M,R_i^{-2}g,p,R_i^{-2n}dV_g)
\longrightarrow(C(Y),o,\mu)
\eeq
in the pointed measured Gromov--Hausdorff sense and 
\beq
\frac{\mu(B_C(o,1))}{\omega_{2n}}=\alpha.\eeq 
Here $C=C(Y)$ is an arbitrary tangent cone at infinity with vertex $o$,
equipped with Euclidean-normalized Hausdorff measure $\mu$. By Lemma~\ref{ext:geo-ls-affine} (\cite[Theorem~1, Proposition~15 and \S4]{LS2}), each such cone
carries the structure of a normal affine variety $X$, with a positive
grading induced by its dilations. If $o$ is smooth as a point of $X$,
this grading yields homogeneous coordinates identifying
$X$ with $\C^n$ (Lemma~\ref{s2:smooth}).
For $n\ge2$, our density gap theorem (Theorem~\ref{s1:cone-gap}) shows that if $\alpha>q_n$, then every affine vertex is smooth. Thus the native affine variety of every tangent cone at infinity
is isomorphic to $\C^n$. To construct global coordinates on $M$, we develop the
three-annulus and coordinate-normalization strategy used in
\cite[Proposition~2.6]{LS1}.
With all affine blowdowns identified with $\C^n$, the weaker bound
$\alpha>1/2$ suffices to produce
$n$ independent holomorphic functions $f_1,\ldots,f_n$ of subquadratic
growth on $M$.
Their asymptotic behavior, together with a growth bound for the Jacobian,
shows that $$F=(f_1,\ldots,f_n):M\longrightarrow\C^n$$ is biholomorphic
(Theorem~\ref{s1:global-from-cones}).\\

If $g$ is Ricci-flat, the smooth affine locus of a blowdown
coincides with its metric regular set by
Lemma~\ref{ext:end-regular-locus} (\cite[\S4, case~(A)]{EQHSKE}).
Thus a smooth affine vertex makes the blowdown Euclidean, and
Bishop--Gromov rigidity gives the holomorphic isometry in
Theorem~\ref{s1:uniformization}.

Finally, suppose that $g$ is Ricci-flat and $\alpha=q_n$.
Since $q_n<1$, the preceding rigidity excludes smooth affine
vertices. The equality statement in Theorem~\ref{s1:cone-gap}
therefore identifies every affine blowdown, in homogeneous coordinates
of weight $n/(n-1)$, with the quadric cone
\[
C_Q=\left\{z\in\C^{n+1}:\sum_{j=0}^n z_j^2=0\right\}.
\]
Proposition~\ref{prop:critical-asymptotics} identifies its metric
with the standard quadric cone metric and gives polynomial
convergence of $g$ and $J$ on the end of $M$.
The classification of asymptotically conical metrics in
Lemma~\ref{ext:end-quadric-classification}
(\cite[\S1.1, p.~2, and Theorem~C(1)]{EQCHClass})
yields precisely the metrics in Theorem~\ref{eq:endpoint},
up to Riemannian isometry and rescaling.
Conversely, both models have asymptotic volume ratio $q_n$.

\vskip 2\baselineskip

\section{Tangent cones and their affine structure}\label{sec:background}\label{sec:geometry}

Assume that $\Ric_g\ge0$ and $\alpha>0$. Fix $p\in M$ and a sequence
$R_i\to\infty$ along which the rescalings in \eqref{geom:blowdown}
converge to $(C(Y),o,\mu)$. We call this limit a \emph{blowdown} of
$M$, or a tangent cone at infinity. By volume convergence, its density
at the vertex is the asymptotic volume ratio of $M$:
\[
  \frac{\mu(B_C(o,1))}{\omega_{2n}}=\alpha.
\]
To relate this density to the complex geometry of the limit, we first
record how the measure scales.

Write $C=C(Y)$ and $r=d_C(o,\cdot)$. The link $Y=\{r=1\}$ has intrinsic
length metric $d_Y$; the restriction of $d_C$ to $Y$ is $2\sin(d_Y/2)$.
For $t>0$ the radial dilation $\delta_t(r,y)=(tr,y)$ multiplies distances
by $t$. Since $\mu$ is the Euclidean-normalized Hausdorff measure
$\mathcal H^{2n}$, it follows that $\mu(\delta_t A)=t^{2n}\mu(A)$.
Define a measure on $Y$ by
\[
  \mu_Y(E):=2n\,\mu\bigl((0,1]\times E\bigr)\qquad(E\subset Y\text{ Borel}).
\]
Applying the scaling law to these sectors and subtracting gives
$\mu((a,b]\times E)=\mu_Y(E)\int_a^b r^{2n-1}\,dr$ for $0\le a<b$.
Thus
\beq\label{geom:polar}
  d\mu=r^{2n-1}\,dr\,d\mu_Y,\qquad
  \frac{\mu_Y(Y)}{2n\omega_{2n}}=\alpha.
\eeq
In particular, $\mu(B_C(o,s))=\alpha\omega_{2n}s^{2n}$ for all $s>0$,
independently of the choice of blowdown. We do not assume uniqueness
of the cone.

The complex structure comes from the approximating manifolds. Here
we may allow them to vary: suppose that
\[
 (M_i,g_i,p_i,dV_{g_i})\longrightarrow(C,o,\mu)
\]
in the pointed measured Gromov--Hausdorff sense, where the $M_i$ are
complete K\"ahler $n$-folds with $\Ric_{g_i}\ge0$ and the limit is a
noncollapsed metric cone based at its vertex. We retain the
notation $r,\delta_t$ and $\mu=\mathcal H^{2n}$. The same sector argument
gives \eqref{geom:polar} with $\alpha$ replaced by the vertex density
$\alpha_C:=\mu(B_C(o,1))/\omega_{2n}$. For a blowdown we use the original
sequence $g_i=R_i^{-2}g$, in which case $\alpha_C=\alpha$.

Fix $\varepsilon=\varepsilon(n)>0$ sufficiently small and set
\[
 \mathcal R_\varepsilon
 =\bigl\{x\in C:\lim_{s\downarrow0}s^{-2n}\mu(B_C(x,s))
                   >\omega_{2n}-\varepsilon\bigr\}.
\]
After passage to a subsequence, limits of holomorphic charts give this
open set a complex manifold structure by Liu--Sz\'ekelyhidi
\cite[Theorem~1.4 and Proposition~2.4]{LS1}, \cite[\S3]{LS2}. The key
point is that the affine realization of the cone extends this structure.

\blemma\label{bg:native-affine}
The cone $C$ admits a homeomorphism
\[
\Phi=(z_1,\ldots,z_N):C\longrightarrow X
\]
onto a normal affine variety $X\subset\C^N$ of complex dimension $n$.
The analytic structure of $X$ pulls back under $\Phi$ to an extension of
the limiting complex structure on $\mathcal R_\varepsilon$. The coordinates
can be chosen homogeneous under the metric dilations:
\[
z_j(\delta_t x)=t^{d_j}z_j(x),
\qquad d_j>0,\quad t>0,
\]
and $\Phi(o)=0$.
\elemma

\bproof
Since $\Ric_{g_i}\ge0$ and the volume ratios about $p_i$ at every fixed
radius converge to $\alpha_C>0$, we can carry out the construction in
\cite[\S3]{LS2} on the same sequence that gives the limiting charts.

The polynomial growth functions in \cite[Proposition~12]{LS2} separate
points of $C$ and give holomorphic coordinates on $\mathcal R_\varepsilon$.
Along a further subsequence we obtain Liu's isometric flow fixing $o$
\cite[Theorem~2]{LiuFlow}. Its closure in the isometry group of the link
is a torus $T$. The decomposition under $T$ gives the homogeneous functions
used in the affine embedding \cite[Proposition~15 and end of \S4]{LS2}.
These functions are holomorphic in the limiting charts. Thus $\Phi$ maps
$\mathcal R_\varepsilon$ homeomorphically and holomorphically onto an open
subset of $X$. The restriction is finite and generically one-to-one, hence
biholomorphic by normality. By continuity at $o$, components of negative
weight vanish and those of weight zero are constant. Removing constant
components leaves positive weights and gives $\Phi(o)=0$.
\eproof

We henceforth identify $C$ with $X$ via $\Phi$. We pull the analytic
structure of $X$ back to $C$; on $\mathcal R_\varepsilon$ this gives
the complex structure defined by the limiting charts. In the other
direction, we give $X$ the
distance $d_X(\Phi(x),\Phi(y))=d_C(x,y)$ and the measure $\Phi_*\mu$.
We continue to write $r$ and $\mu$ for the vertex distance and the
measure. For a tangent cone at infinity we call $X$ the \emph{affine
blowdown} associated with the chosen convergence.

Under this identification $\delta_t$ acts by $z_j\mapsto t^{d_j}z_j$.
Thus a monomial $z^k$ has weight $\sum_j k_jd_j$. If a polynomial
$P=\sum_d P_d$ vanishes on $X$, where $P_d$ is its part of weight $d$,
then $\sum_d t^d P_d=0$ on $X$ for every $t>0$. The distinct powers of
$t$ are linearly independent, so each $P_d$ vanishes on $X$. Hence the
metric dilations induce a grading of the coordinate ring, even when the
weights are incommensurable:
\[
 R=\C[X]=\bigoplus_{d\ge0}R_d,\qquad
 R_d=\{f\in R:f(\delta_t x)=t^d f(x)\text{ for all }x\in X,\ t>0\}.
\]
We call this the \emph{native grading} to distinguish it from auxiliary
gradings obtained by choosing integer weights.

\blemma\label{s2:smooth}
Let $\mathfrak m\subset\C[X]$ be the maximal ideal of the vertex. Choose
a subset of the homogeneous embedding coordinates whose classes form a
basis of the cotangent space $\mathfrak m/\mathfrak m^2$. These coordinates
generate $\C[X]$ as a $\C$-algebra. If the vertex is smooth on $X$, there
are $n$ such coordinates and they give an algebraic isomorphism
$X\cong\C^n$. In these coordinates, for $a\ge0$, an entire function is
$O((1+r)^a)$ if and only if it is a polynomial all of whose monomials
have weight at most~$a$.
\elemma
\bproof
The embedding coordinates generate $\mathfrak m$, and hence span
$\mathfrak m/\mathfrak m^2$. To lift a basis to algebra generators,
argue by induction on the distinct embedding weights. A coordinate
of weight $d$ agrees modulo $\mathfrak m^2$ with a linear combination of
the chosen coordinates of weight $d$. Represent the difference by a
polynomial with no terms of ordinary degree less than two, and retain
only terms of weight $d$. Every factor of each remaining monomial has
weight strictly less than $d$. For the smallest weight no such term
occurs; for larger weights the induction hypothesis expresses every
factor in the chosen coordinates. This proves the generation assertion.

At a smooth vertex the cotangent space has dimension $n$. The $n$
generators give a closed embedding $X\hookrightarrow\C^n$, necessarily
onto since $\dim X=n$.

Write $z_1,\ldots,z_n$ for these coordinates and $d_j$ for their weights.
Dilation takes the closed unit polydisc, on which $r\le C_0$, onto
$\{|z_j|\le t^{d_j}\}$, where $r\le C_0t$. For an entire function of growth
$O((1+r)^a)$, Cauchy's estimate on the latter polydisc bounds the coefficient
of $z^k$ by $O(t^{a-\sum_j k_jd_j})$ as $t\to\infty$. Hence terms of weight
greater than $a$ vanish, and only finitely many remain since $d_j>0$.
Conversely a monomial of weight $d$ is $O(r^d)$ by homogeneity and
compactness of the link, which gives the required bound.
\eproof

The spaces of regular functions of bounded weight are finite-dimensional
even at a singular vertex. In the next section we recover $\alpha_C$ from
the growth of their dimensions.

\section{The sharp density gap}\label{sec:affine-gap}

\btheorem\label{s1:cone-gap}
Let $(C,o,\mu)$ be a metric cone arising as a noncollapsed pointed
measured Gromov--Hausdorff limit of $(M_i,g_i,p_i,dV_{g_i})$, where
$(M_i,g_i)$ are complete K\"ahler $n$-folds with $\Ric_{g_i}\ge0$ and
$n\ge2$. Let $X$ be the affine realization in Lemma~\ref{bg:native-affine}
associated with this convergence. Write
$\alpha_C=\mu(B_C(o,1))/\omega_{2n}$. If $o$ is singular on $X$, then
\[
 \alpha_C\le 2\left(\frac{n-1}{n}\right)^n.
\]
In this case equality forces $X$ to be isomorphic, as a graded affine
variety, to a nondegenerate quadric cone with all coordinates of weight
$n/(n-1)$. In particular,
$\alpha_C>q_n$ implies $X\cong\C^n$.
\etheorem

The factor $2$ and the drop from $n$ to $n-1$ have a common origin.
A general linear projection at a singular vertex has at least two
sheets. After a finite change of parameter, follow two sheets over a
punctured general line towards the origin. At each of the two moving
points take jets of order $<k$. As the points coalesce at the vertex,
the flat limit gives a quotient of the local ring of dimension
$2\binom{n+k-1}{n}$. The coordinates separating the sheets impose a
second constraint: the local integrability exponent of the resulting
ideal is at most $(n-1)/k$ for every admissible measure, in the sense
specified below.

To see how these two facts bound the density, we first express
$\alpha_C$ by counting regular functions of bounded weight. This lets us
bound $n^n\alpha_C$ in terms of colength and integrability, first for
homogeneous ideals and then for local ideals. Applied to the two jets,
the bound gives $n^n\alpha_C\le 2(n-1)^n$. At equality the same count
will constrain the individual weights.

\subsection{Measured density and homogeneous functions}
Throughout this section and Appendix~\ref{app:cone-analysis} we use the
sequence with $\Ric_{g_i}\ge0$ and the affine realization of
Theorem~\ref{s1:cone-gap}. To count functions of bounded weight we
compare logarithmic potentials on $X$ with those pulled back by finite
maps to $\C^n$. We first identify the Monge--Amp\`ere measure of $r^2$.

In the homogeneous coordinates of Lemma~\ref{bg:native-affine},
Liu's isometric flow acts by $z_j\mapsto e^{id_js}z_j$
\cite[Proposition~15 and end of \S4]{LS2}. Its closure $T$ preserves
$r$ and $\mu$. It also preserves the modulus of each homogeneous
polynomial, since the flow multiplies it by a phase. We use the normalization
$d^c=i(\bar\partial-\partial)/(2\pi)$, $D=dd^c=(i/\pi)\partial\bar\partial$.

\blemma\label{bg:actual-measure}\label{app:actual-measure}
Set $\rho=r^2$. Both $\rho$ and $\log(\varepsilon+\rho)$, $\varepsilon>0$,
are continuous plurisubharmonic (PSH) functions on $X$. The measure
$\nu=(D\rho)^n$ satisfies
\begin{equation}\label{eq:actual-cone-measure}
\begin{gathered}
 \nu=(2/\pi)^n n!\,\mu,\qquad \nu\{\rho<s\}=2^n\alpha_Cs^n,\qquad s>0,\\
 (D\log(\varepsilon+\rho))^n=
 \frac{\varepsilon\nu}{(\varepsilon+\rho)^{n+1}} .
\end{gathered}
\end{equation}
In holomorphic coordinates on $X_{\rm reg}$ one has $d\mu=e^{-\psi}dV_E$
for a PSH function $\psi$. Proper analytic subsets are $\mu$-null, and
the Euclidean volume induced by the embedding is locally bounded above
by a constant times $\mu$.
\elemma
We prove the lemma in Appendix~\ref{app:cone-analysis}.

\blemma\label{lem:hilbert-density}
For the native grading $R=\bigoplus_d R_d$ of the coordinate ring, set
$R_{<s}=\bigoplus_{d<s}R_d$. Then
\begin{equation}\label{eq:gap-native-hilbert}
              \lim_{s\to\infty} n!s^{-n}\dim R_{<s}=\alpha_C .
\end{equation}
\elemma
\bproof
The weights need not be commensurable, but we can make them nearly equal
by taking powers. For $L>W=\max_i d_i$ put $p_i=z_i^{\lceil L/d_i\rceil}$,
of weight in $[L,L+W)$. Since each $z_i$ is integral over $\C[p_1,\ldots,p_N]$,
$p=(p_i)$ is finite onto its image. The projective closure of $p(X)$ meets
the hyperplane at infinity in dimension at most $n-1$. Project to $\C^n$
with projectivized kernel disjoint from this set and call the composite
$y$. Then $|y|$ is comparable to $|p|$ at infinity: otherwise a limiting
direction of $p(X)$ there would lie in the kernel. Since $\max_i|z_i|$
has positive minimum on the link, dilation gives
\[
 c_L r^L\le |y|\le C_L r^{L+W}\qquad(r\gg1).
\]
Thus $y$ is proper. Its fibres are compact affine varieties, hence finite,
and its closed analytic image has dimension $n$, so $y$ is onto.

We estimate the degree $m$ of $y$ by comparing the total Monge--Amp\`ere
masses of $v=\frac12\log(1+r^2)$ and $u=\frac12\log(1+|y|^2)$.
Radial integration in \eqref{eq:actual-cone-measure} gives
\[
 \int_X(Dv)^n=\alpha_C\int_0^\infty\frac{n s^{n-1}}{(1+s)^{n+1}}\,ds
 =\alpha_C.
\]
The corresponding mass on $\C^n$ is one. Pulling back off the branch
values and summing over the $m$ sheets gives $\int_X(Du)^n=m$.

If $a,b$ are continuous PSH functions on $X$ with $b-a\to+\infty$ at
infinity, $\max(a+C,b)$ agrees with $b$ off a compact set and hence has
the same mass by Stokes' theorem. For large $C$ the maximum agrees with
$a+C$ near any given compact set. Exhausting $X$ gives
$\int_X(Da)^n\le\int_X(Db)^n$. Comparing $u$ with $(L-\epsilon)v$ and
$(L+W+\epsilon)v$ and letting $\epsilon\downarrow0$ yields
$L^n\alpha_C\le m\le(L+W)^n\alpha_C$.

Choose a linear form $h$ separating one regular fibre of $y$. Its values
are distinct on a general fibre $y^{-1}(b)$, so their Vandermonde matrix
is invertible. Thus the products $h^jy^\beta$, $0\le j<m$, $|\beta|\le k$,
are independent: in any relation the coefficient of each $h^j$ vanishes
for general $b$. Every homogeneous component of these products has
weight at most $(L+W)k+(m-1)W$. Conversely,
inverting the transpose of the same matrix recovers $f\in R_{<s}$ on
general fibres from the $m$ traces
\[
 b\longmapsto\sum_{y(x)=b}h(x)^jf(x),\qquad 0\le j<m.
\]
These traces extend holomorphically across the branch values by local
boundedness, which follows from properness. The lower bound on $|y|$
gives growth $O_f((1+|b|)^{(s+(m-1)W)/L})$. By Cauchy's estimates each
trace is a polynomial of degree at most $(s+(m-1)W)/L$. Counting monomials
and taking $k$ maximal with $(L+W)k+(m-1)W<s$ for the lower bound yields
\[
 \frac{m}{(L+W)^n}\le\liminf_{s\to\infty}\frac{n!\dim R_{<s}}{s^n}
 \le\limsup_{s\to\infty}\frac{n!\dim R_{<s}}{s^n}\le\frac{m}{L^n}.
\]
The degree bounds squeeze both limits to $\alpha_C$ as $L\to\infty$.
\eproof

At a smooth vertex, Lemma~\ref{s2:smooth} gives polynomial coordinates
of weights $d_1,\ldots,d_n$. Counting lattice points in the simplex
$k_j\ge0$, $\sum_j d_jk_j<s$ by unit cubes now gives
$\alpha_C=1/\prod_jd_j$.

We next relate $\alpha_C$ to the order of a logarithmic pole at $o$.
For a holomorphic tuple $f$ and a measure $\sigma$, define the local
integrability exponent at the point in question by
\[
 c_\sigma(f)=\sup\{c\ge0:|f|^{-2c}\in L^1_{\rm loc}(\sigma)\}.
\]
Two generating tuples of the same ideal $I$ are holomorphic combinations
of one another, so their norms are locally comparable. We write $|I|$ for
either norm and $c_\sigma(I)$ for the common exponent. For an ideal of
$R$ we use its generators as holomorphic germs at the point in question.

We shall use the following elementary fact about projections. For an
embedded $m$-dimensional germ at $0$, the projectivized kernel of a
general linear projection $y$ to $\C^m$ misses the projectivized tangent
cone, of dimension $m-1$. Thus in complementary coordinates $z$ we have
$|z|\le C|y|$ near $0$; otherwise a limiting secant direction would lie
in the kernel. In particular $y$ has an isolated zero and is finite
onto the target germ.

\bproposition\label{s2:intrinsic-volume}
Suppose the homogeneous regular functions in a tuple $f$ have an isolated
common zero at $o$. A general linear projection $F$ of $f$ to $\C^n$ is
finite near $o$. If its local degree is $d$, then
\begin{equation}\label{gap:hom-bound}
                         n^n\alpha_C\le d\,c_\mu(f)^n .
\end{equation}
\eproposition
\bproof
The isolated zero makes $f$ finite onto its image germ. Applying the
secant estimate to that germ gives $|F|\le|f|\le C|F|$ for a general
orthogonal projection. We use $f$ to retain $T$-invariance and $F$ to
compute the mass of a logarithmic pole.

On $B=\{\rho<1\}$ set $E(v)=\frac1{n+1}\int_B v(Dv)^n$. By
\eqref{eq:actual-cone-measure}, the radial potential
$v_0=(n+1)\log[(\varepsilon+\rho)/(1+\varepsilon)]$ has mass
\[
 M_\varepsilon=\int_B(Dv_0)^n=\frac{2^n(n+1)^n\alpha_C}{(1+\varepsilon)^n}.
\]
For every continuous $T$-invariant PSH function $v$ on $B$ with zero
boundary values and $0\ge v\ge L(\rho-1)$ for some $L>0$, the comparison
proved in Appendix~\ref{app:cone-analysis} reads
\begin{equation}\label{eq:a-ding}
 \log\int_B e^{-v}d\nu\le\log\int_Be^{-v_0}d\nu+
                    [E(v_0)-E(v)]/M_\varepsilon .
\end{equation}

To match the mass $M_\varepsilon$, take $a=(M_\varepsilon/d)^{1/n}$.
Near $o$ consider the truncations
\[
 v_P=\max(a\log|f|-C_0,-P),\qquad
 w_P=\max(a\log|F|-C_0,-P).
\]
Choose $C_0$ so both logarithmic terms are negative on $\overline B$.
Fix a small ball about $o$ on whose closure $F$ vanishes only at $o$.
Outside it take the maximum of each truncation with $L(\rho-1)$. For
$L$ large this barrier lies below both logarithms near the inner boundary
and dominates near $\partial B$, giving continuous PSH functions with zero
boundary values. For each $P$, a larger coefficient gives a lower barrier
on all of $B$.
The moduli of the components of $f$ are $T$-invariant, so \eqref{eq:a-ding}
applies to $v_P$. For $w_P$ no invariance is needed: since $w_P\le v_P$,
the mixed-product formula in Appendix~\ref{app:cone-analysis} gives
$E(w_P)\le E(v_P)$.

For large $P$ the mass of $(Dw_P)^n$ in the small ball is $da^n$,
supported on the truncation level $a\log|F|-C_0=-P$. Indeed, in the
target $D\log|y|$ has rank $n-1$ off $0$. The mass of $\log|y|$
truncated from below is therefore concentrated on the truncation sphere
and equals one by Stokes' theorem and the normalization
\[
 \int_{|y|=1}d^c\log|y|\wedge(D\log|y|)^{n-1}=1.
\]
For large $P$ the full inverse image of the sphere of radius
$e^{(C_0-P)/a}$ in the small ball lies in a finite representative of $F$.
Smooth the maximum, change variables on all $d$ sheets and pass to the
locally uniform limit. Outside this ball $w_P$ is fixed for large $P$
and has finite mass, since it equals the barrier near $\partial B$. Thus
\[
 -(n+1)E(v_P)\le -(n+1)E(w_P)=Pda^n+O(1)=PM_\varepsilon+O(1).
\]
On the sublevel set $S_P=\{a\log|f|-C_0<-P\}$ in the small ball we have
$e^{-v_P}=e^P$. By \eqref{eq:a-ding},
$\nu(S_P)\le C_\varepsilon e^{-nP/(n+1)}$. Integrating this bound
against $e^{2cP/a}\,dP$ gives local integrability of $|f|^{-2c}$ for
$2c<na/(n+1)$, since $\nu$ is proportional to $\mu$. Thus
$2c_\mu(f)\ge na/(n+1)$. Substituting $a^n=M_\varepsilon/d$ and letting
$\varepsilon\downarrow0$ gives \eqref{gap:hom-bound}.
\eproof

For jets it is the colength of the ideal, rather than the degree of a
projection, that we can compute. To pass from one to the other, we count
functions of bounded weight vanishing to high order along the ideal
and estimate the dimension left for jets pulled back by the projection.

\blemma\label{v12:jet-count}
Let $I_k\subset R=\C[X]$ be homogeneous ideals of finite colength
supported at $o$, with $I_1^k\subset I_k$. If $kc_\mu(I_k)\le A$ for all
$k\ge1$ and some $A>0$, then
\[
 n^n\alpha_C\le A^n\liminf_{k\to\infty}
                   n! k^{-n}\dim_\C R/I_k .
\]
\elemma
\bproof
Put $U_s=\bigoplus_{d\le s}R_d$ and $W_0=\max_i d_i$. Let $\mathfrak m_o$
denote the maximal ideal of $o$ in $R$. Choose $l$ with
$\mathfrak m_o^l\subset I_1$, so $\mathfrak m_o^{lk}\subset I_k$. A monomial
of weight $s$ has ordinary degree at least $s/W_0$. Hence, for
$C=(l+1)W_0$, all monomials of weight $>Ck-W_0$ belong to $I_k$.
Removing any one factor from a monomial of weight $>Ck$ thus leaves a
monomial in $I_k$. Induction on ordinary degree shows that
$V_k=I_k\cap U_{Ck}$ generates $I_k$. Since $U_{Ck}$ maps onto $R/I_k$,
we have $\dim V_k=\dim U_{Ck}-\dim R/I_k$.

Fix $k$. A homogeneous basis of $V_k$ has isolated common zero at $o$.
Proposition~\ref{s2:intrinsic-volume} gives a map $F$ of local degree $d$
with $|I_k|$ comparable to $|F|$ near $o$. To count independent products
we use a second basis. At a smooth point take centred affine linear
coordinates $u_1,\ldots,u_n$. Taylor expansion is injective on $V_k$ and
hence so is a sufficiently long jet, by finite dimensionality. Row reduction
in graded lexicographic order gives a basis $f_e$ with distinct initial
exponents $e$. For $0\le\beta_i<p$ the products $f_e^p u^\beta$ have distinct
initial exponents $pe+\beta$, so are independent. They are $O(|F|^p)$ at
$o$ since $f_e\in I_k$.

Now choose a linear form $h$ separating one regular fibre of a finite
representative of $F$. The bounded traces
$T_{ij}(y)=\sum_{F(x)=y}h(x)^{i+j}$, $0\le i,j<d$, extend across branch
values. As a squared Vandermonde determinant, $\det T$ is generically
nonzero. Put $b=\operatorname{ord}_0\det T$. If $\sum_{j<d}h^jP_j(F)=O(|F|^p)$,
multiplication by $h^i$ and summation over the sheets give
$TP=O(|y|^p)$ for $P=(P_j)$. Multiplying by the adjugate gives
$\operatorname{ord}_0 P_j\ge p-b$. Hence for $p>b$ the polynomials $P_j$
of degree $<p-b$ contribute $d\binom{n+p-b-1}{n}$ independent functions
modulo the first family.

Both families lie in $U_{p(Ck+nW_0)+O_k(1)}$, since the components of
$F$ belong to $U_{Ck}$ and the $u_i$ and $h$ to $U_{W_0}$. Thus
\[
 p^n\dim V_k+d\binom{n+p-b-1}{n}\le\dim U_{p(Ck+nW_0)+O_k(1)}.
\]
Divide by $p^n$ and let $p\to\infty$ with $k$ fixed. Since
$R_{<s}\subset U_s\subset R_{<s+1}$, Lemma~\ref{lem:hilbert-density} gives
$n!\dim V_k+d\le\alpha_C(Ck+nW_0)^n$. Now \eqref{gap:hom-bound} yields
$d\ge n^n\alpha_C k^n/A^n$. Substitute the formula for $\dim V_k$ and
use $n!\dim U_{Ck}=\alpha_C(Ck)^n+o(k^n)$. Dividing by $k^n$ and taking
the lower limit gives the claim.
\eproof

\subsection{The cost of separating two sheets}\label{sec:gap-sheets}

The ideals obtained by letting two points coalesce need not be
homogeneous. More generally, a local ideal of finite colength at a point
$P\in X$ imposes finitely many conditions on $R$. We will replace the
ideal of regular functions satisfying these conditions by a homogeneous
ideal supported at $o$, without changing the colength. To control the
integrability exponent in this passage, and later to extend coordinates
separating the sheets, we use the following $L^2$ estimate.

We call a locally finite measure $\sigma$ on a normal germ \emph{admissible}
if it gives no mass to the singular locus and in smooth charts has the
form $d\sigma=e^{-\psi}dV_E$ with $\psi$ PSH. By Lemma~\ref{bg:actual-measure},
$\mu$ is admissible. Fix such a measure $\sigma$ on a Stein representative
$U$ of the germ. Let $D$ be a disc of radius $R_D$ centred at $t_0$,
and let $\phi$ be PSH on $U_{\rm reg}\times D$.
Every holomorphic $h$ on $U$ for which the right-hand side below is finite
admits a holomorphic extension $H$ to $U\times D$ with $H(\cdot,t_0)=h$ and
\begin{equation}\label{eq:disc-ext}
 \fint_D\int_U |H(x,t)|^2 e^{-\phi(x,t)}d\sigma(x)dA(t)
 \le\int_U |h|^2e^{-\phi(\cdot,t_0)}d\sigma .
\end{equation}
Take a finite projection of the germ (or the affine cone). Remove from
$U$ the inverse image of a hypersurface containing the branch values and
the image of the singular locus. The complement is Stein, being the closed
graph in $U\times\C$ of the reciprocal of a defining function for the
deleted divisor. There the pullback $\tau$ of the base holomorphic volume
form never vanishes. With $|\tau|^2$ its associated positive volume form,
$\log(|\tau|^2/d\sigma)$ differs from $\psi$ by a pluriharmonic term.

Apply \cite[Theorem~1.1]{GZ12} to $h\tau$ with weight
$\phi+\log(|\tau|^2/d\sigma)$, auxiliary weight zero and defining function
$q=(t-t_0)/R_D$. Divide the extended form by $dq\wedge\tau$ to obtain
$H$. Since $i\,dq\wedge d\bar q=2\,dA/R_D^2$, the constant $2\pi$ in the
extension theorem gives constant one for normalized disc area. On
$U_{\rm reg}$ local upper bounds for $\phi$ and $\psi$ give ordinary $L^2$
removability across the deleted divisor. Normality extends $H$ across the
singular locus, and the deleted sets are $\sigma$-null.

\blemma\label{gap:initial-transfer}
Let $K_k$ be ideals of finite colength in the local ring at $P\in X$, with
$K_iK_j\subset K_{i+j}$. Suppose that $kc_\sigma(K_k)\le A$ for every
$k\ge1$ and every admissible measure $\sigma$ at $P$. Then
\[
 n^n\alpha_C\le A^n\liminf_{k\to\infty}
                  n!k^{-n}\dim_\C(\mathcal O_{X,P}/K_k).
\]
\elemma
\bproof
Fix $k$ and put $H=\mathcal O_{X,P}/K_k$. Choose $l$ such that
$\mathfrak m_P^l\subset K_k$. Taylor truncation in ambient coordinates
modulo this power gives a surjection $R\to H$. Its kernel $J_k$ generates
$K_k$ at $P$: it contains all monomials of degree $l$ in the centred
coordinates and the Taylor truncations of the elements of $K_k$.

Let $F_k$ be the ideal of highest-weight parts of $J_k$ and $H_{<d},H_{\le d}$
the images of the corresponding weight cutoffs in $H$. The surjection
$R_d\to H_{\le d}/H_{<d}$ has kernel $F_k\cap R_d$: a kernel element $f$
satisfies $f-g\in J_k$ for some $g$ of lower weights, and conversely each
homogeneous combination of highest parts lifts to the same combination in
$J_k$ up to lower weights. Summing over $d<s$ gives
\begin{equation}\label{eq:filtered-rank}
 \dim H_{<s}=\dim\operatorname{im}(R_{<s}\longrightarrow R/F_k).
\end{equation}
For $s$ large this yields $\dim R/F_k=\dim H$. The finite-dimensional
graded quotient is supported at $o$, since each positive-weight element
acts nilpotently. Taking highest parts of products in $J_iJ_j\subset J_{i+j}$
gives $F_iF_j\subset F_{i+j}$.

The rank identity \eqref{eq:filtered-rank} uses the native weights,
which need not be integers. To obtain a holomorphic family over a disc
we choose auxiliary integer weights for this fixed $k$. Only finitely
many comparisons need to be preserved. Choose generators $g_l$ of $J_k$
including elements whose highest parts generate
$F_k$, and lift each weight component to a homogeneous polynomial. In these
representatives and a finite homogeneous set of equations for $X$, ties
between monomial weights impose rational linear equations. Rational points
are dense in their solution space, while positivity and strict comparisons
persist near the native weights. Clearing denominators of a nearby rational
solution gives positive integers $a_j$ and a contracting action
$D_t(z_j)=t^{a_j}z_j$ preserving $X$. For $b_l$ the largest new weight in
$g_l$, the polynomials $G_l(x,t)=t^{b_l}g_l(D_{1/t}x)$ specialize to the
native highest parts at $t=0$. Thus they generate $F_k$ there and the
translate of $J_k$ by $D_t$ for $t\ne0$.

The auxiliary action $D_t$ need not preserve $\mu$; this is why the
hypothesis concerns all admissible measures. For $0<a<c_\mu(F_k)$,
apply \eqref{eq:disc-ext} on a small Stein neighbourhood of $o$ to
extend $1$ from $t=0$ with weight $a\log|G|^2$.
The extension is bounded away from zero near $(o,0)$, hence near
$(D_tP,t)$ for all small $t$. By Fubini, $|G(\cdot,t)|^{-2a}$ is integrable
near $D_tP$ for almost every such $t$. Pulling back for one nonzero $t$
gives $a\le c_{D_t^*\mu}(K_k)\le A/k$: the Jacobian contributes only a
pluriharmonic term, so $D_t^*\mu$ is admissible. Thus $kc_\mu(F_k)\le A$.
In particular $A>0$ by the preceding estimate for homogeneous generators of
$F_1$. The length equality and $F_1^k\subset F_k$ give the claim by
Lemma~\ref{v12:jet-count}.
\eproof

The case $s=0$ of the next lemma gives the density gap. We include a
one-dimensional factor to treat points off the vertex in the equality case.

\blemma\label{lem:two-sheets}
Let $Z\subset\C^N_{y,z}$ be a normal germ of dimension $m$ at $0$, and
let $p_1(t),p_2(t)$ be two holomorphic arcs in $Z$ through $0$ with the
same $y$-coordinates $y(t)$. Assume that $p_1(t)$ and $p_2(t)$ are distinct
smooth points for $t\ne0$ and that $|z|\le C|y|^b$ near $0$ for some
$b>0$. Suppose $(X,P)$ is biholomorphic to $(Z\times\C^s,0)$, where
$s=0$ or $1$. Then for every $\lambda>0$ with $b<m+s\lambda$,
\begin{equation}\label{eq:two-point-local}
       n^n\alpha_C\le 2\lambda^{-s}(m+s\lambda-b)^n,
       \qquad n=m+s .
\end{equation}
\elemma
\bproof
Use the given germ isomorphism to work on $Z\times\C^s$. In particular,
when $s=0$ we may regard the arcs $p_i$ as arcs in $X$ through $P$.
Let $D$ be a small parameter disc with coordinate $t$ and let
$\mathcal I_1,\mathcal I_2$ be the graph ideals of the two arcs in
$Z\times D$. To preserve the total jet
dimension when the points coalesce, set
\[
 J_k=\mathcal I_1^k\cap\mathcal I_2^k,\qquad
 \widetilde J_k=\{f:t^a f\in J_k\text{ for some }a\in\Z_{\ge0}\},
\]
and write $L_k$ for the restriction of $\widetilde J_k$ to $t=0$.
The quotient by $J_k$ embeds in the direct sum of the two graph
thickenings $\mathcal O_{Z\times D}/\mathcal I_i^k$, each finite over $D$.
Its torsion over $\C\{t\}$ is precisely $\widetilde J_k/J_k$. Thus the
quotient by $\widetilde J_k$ is finite and torsion-free over the discrete
valuation ring $\C\{t\}$, hence free. Away from $t=0$ its fibres are the
direct sums of the two spaces of jets of order $<k$. Computing the rank
on such a fibre and specializing at $0$ gives
\[
 \dim_\C(\mathcal O_{Z,0}/L_k)=2\binom{m+k-1}{m}.
\]
If $t^a f\in J_i$ and $t^c g\in J_j$, then $t^{a+c}fg\in J_{i+j}$.
Thus $L_iL_j\subset L_{i+j}$, and the inclusions $L_{k+1}\subset L_k$
also follow by specialization. Since the components of $y-y(t)$ belong
to both graph ideals, $(y)^k\subset L_k$. Put $L_h=\mathcal O_{Z,0}$ for
$h\le0$.

For $s=0$ take $K_k=L_k$. For $s=1$ assign the extra variable $u$ weight
$\lambda$ and set
\[
 K_k=\sum_{j=0}^{\lceil k/\lambda\rceil}u^jL_{\lceil k-\lambda j\rceil}.
\]
The nesting of the $L_h$ and the inequality
$\lceil v\rceil+\lceil w\rceil\ge\lceil v+w\rceil$ give $K_iK_j\subset K_{i+j}$.
At $u^j$ the coefficient space of the quotient is
$\mathcal O_{Z,0}/L_{\lceil k-\lambda j\rceil}$, zero for $j\ge k/\lambda$.
Summing and passing to the Riemann integral
$\int_0^{1/\lambda}(1-\lambda v)^m\,dv=1/(\lambda(m+1))$ gives, in both cases,
\[
 \lim_{k\to\infty}n!k^{-n}\dim_\C(\mathcal O_{X,P}/K_k)=2\lambda^{-s}.
\]

We claim $kc_\sigma(K_k)\le m+s\lambda-b$ for every admissible $\sigma$.
Replace $L_h$ by $\widetilde J_h$ (the unit ideal for $h\le0$) in the
construction of $K_k$. A generating tuple $G$ for this family generates
$K_k$ at $t=0$. Since $(y)^k\subset K_k$, we have $|y|^k\le C|K_k|$ and
hence $|z_l|\le C_k|K_k|^{b/k}$. If the claim fails, choose
\[
 (m+s\lambda)/k<a<c_\sigma(K_k)+b/k.
\]
Then $|z_l|^2|K_k|^{-2a}\le C_k^2|K_k|^{-2(a-b/k)}$ is locally integrable.
By \eqref{eq:disc-ext} each $z_l$ extends to a holomorphic function $H_l$
with finite squared norm for the weight $a\log|G|^2$.

By Fubini, on almost every small nonzero fibre all $H_l$ have finite
weighted norm. Fix such a $t$ and take smooth coordinates $w$ on $Z$
centred at either $p_i(t)$. On $|w|<r$, $|u|<r^\lambda$ (omit $u$ for
$s=0$), we have $G=O_t(r^k)$: the coefficient of $u^j$ vanishes in $w$ to
order at least $\max(0,\lceil k-\lambda j\rceil)$. If $H_l$ were nonzero at
the centre, its weighted squared norm on this box would be at least
$c_t r^{2(m+s\lambda-ak)}$, since $\psi$ is locally bounded above. This
diverges as $r\downarrow0$, so all $H_l$ vanish at both moving points.

Write $H_l=z_l+t h_l$ and lift the germs $h_l$ to the ambient space.
The map $(y,z,u,t)\mapsto(y,z+t h,u,t)$ has invertible differential at
the origin. Yet for arbitrarily small nonzero $t$ as above, the points
$(p_i(t),0,t)$ both lie in a single neighbourhood of injectivity and
both map to $(y(t),0,0,t)$, a contradiction. This proves the exponent
bound. Lemma~\ref{gap:initial-transfer} and the length computation now
give \eqref{eq:two-point-local}.
\eproof

Now take a general finite linear projection at the singular vertex $o$.
Its degree is at least two, since a finite map of degree one onto a
normal germ is an isomorphism. Over a punctured general line through
$0$ the projection is unbranched. A finite change of parameter
trivializes the monodromy, and two distinct sheets give arcs extending through
$o$ by the secant bound. Taking $s=0$ and $b=1$ in \eqref{eq:two-point-local}
gives $n^n\alpha_C\le2(n-1)^n$. Here the factor two counts the two jet
spaces, while the gain of one in the exponent comes from extending the
separating coordinates $z_l$. Thus $\alpha_C>q_n$ forces $o$ to be smooth,
and Lemma~\ref{s2:smooth} gives $X\cong\C^n$.

\subsection{Equality and the native weights}

Put $W=n/(n-1)$. At density $q_n$ we have $\alpha_C W^n=2$, so
\eqref{eq:gap-native-hilbert} gives $\dim R_{<Wk}\sim 2k^n/n!$. This
agrees to leading order with the combined dimension of the two jet
spaces, but does not by itself control the rank of evaluation. By
comparing the weight filtration and the filtration of the colliding jets
with their midpoint, we show that raising the cutoff to $ak$ for any
fixed $a>W$ leaves a cokernel of dimension $o(k^n)$.

\blemma\label{v11:collision-rigidity}
Let $p_1(t),p_2(t)$ be the arcs of Lemma~\ref{lem:two-sheets} with
$P=o$, $s=0$ and $b=1$, viewed in $X$ via the germ isomorphism.
Suppose $\alpha_C=q_n$ and fix $a>W$. For each $k\ge1$ the evaluation map
\[
 R_{<ak}\longrightarrow
 \bigoplus_{i=1}^2\mathcal O_{X,p_i(t)}/\mathfrak m_{p_i(t)}^k
\]
has cokernel of dimension at most $e_k=o(k^n)$ whenever
$0<|t|<\varepsilon_k$, where $\varepsilon_k>0$ may depend on $k$.
\elemma
\bproof
Let $L_j$ be the central collision ideals and $F_j$ the ideals of
highest-weight parts of $\ker(R\to\mathcal O_{X,o}/L_j)$. The $F_j$ form
a decreasing filtration with $F_0=R$ and $F_iF_j\subset F_{i+j}$. The
two-sheet estimate $jc_\sigma(L_j)\le n-1$ for all admissible $\sigma$
and $j\ge1$ gives $jc_\mu(F_j)\le n-1$ by the proof of
Lemma~\ref{gap:initial-transfer}.

In each $R_d$ choose a basis adapted to the subspaces $F_j\cap R_d$.
To a basis vector assign $x=d/W$ and the last level $j$ at which it
belongs to $F_j$, allowing $j=\infty$. The vectors with $j<k$ represent
a basis of $R/F_k$. By \eqref{eq:filtered-rank} the cokernel of the
central evaluation $R_{<ak}\to\mathcal O_{X,o}/L_k$ has dimension
\[
 e_k=\#\{j<k,\ x\ge ak/W\}.
\]
Counting basis vectors separately gives $\#\{j<k\}=2\binom{n+k-1}{n}$
and $\#\{x<k\}=\dim R_{<Wk}$.

To bound $e_k$ we must count the vectors on which the two cutoffs
disagree. Such a vector contributes a definite amount to the convexity
gap for a suitable truncation of the two levels. We therefore need the
corresponding count for their midpoint $m=(j+x)/2$. The vectors with
$m\ge k$ span
\[
 G_k=\bigoplus_d(R_d\cap F_{\max(0,\lceil 2k-d/W\rceil)}).
\]
Since weights add and $F_iF_j\subset F_{i+j}$, we have
$G_iG_j\subset G_{i+j}$ for $i,j\ge0$. In particular $G_0=R$ makes
each $G_k$ an ideal. For $k\ge1$ it contains every $R_d$ with $d\ge2Wk$
but no nonzero constant, so it has finite colength and is supported at $o$.

We claim that $kc_\mu(G_k)\le n-1$. For each generator $g$ of weight
$d$ in a finite homogeneous generating set of $G_k$, put
$h=\max(0,\lceil2k-d/W\rceil)$. Choose $K\ge1$ divisible by all positive
values of $h$. In a small vertex ball let $E_t=\{|F_K|<t^K\}$ for
$0<t<1$. On $E_t$ we have $|g|\le Ct^h$, since $g^{K/h}\in F_K$ for
$h>0$ and $g$ is bounded for $h=0$. Dilation by $t^{1/W}$ contributes
a factor $t^{d/W}$. Thus $h+d/W\ge2k$ gives $|G_k|\le Ct^{2k}$ on
$\delta_{t^{1/W}}E_t$, of measure $t^{2n/W}\mu(E_t)=t^{2(n-1)}\mu(E_t)$.

If $n-1<c<kc_\mu(G_k)$, take the ball small enough that $|G_k|^{-2c/k}$
is integrable. Its integral on the dilated set dominates a positive
constant times $t^{-4c+2(n-1)}\mu(E_t)$, so $\mu(E_t)\le Ct^{4c-2(n-1)}$.
Integrating against $t^{-2K\beta-1}\,dt$ on $(0,1)$ and using Fubini gives
$|F_K|^{-2\beta}\in L^1(\mu)$ on the ball for $0<K\beta<2c-(n-1)$.
It follows that $Kc_\mu(F_K)\ge2c-(n-1)>n-1$, a contradiction.
Applying Lemma~\ref{v12:jet-count} to $G_k$ now gives
\[
 \liminf_{k\to\infty} n!k^{-n}\#\{m<k\}
 \ge n^n\alpha_C/(n-1)^n=2.
\]

For $v=j,x,m$ write $H_v(S)=\sum(S-v)_+$, with $(S-\infty)_+=0$.
These sums integrate the counts $\#\{v<s\}$ over $0<s<S$; the bounds
at integer thresholds extend to real thresholds by monotonicity. Thus
\[
 H_j(S)\sim H_x(S)\sim\frac{2S^{n+1}}{(n+1)!},\qquad
 \liminf_{S\to\infty}\frac{H_m(S)}{S^{n+1}}\ge\frac{2}{(n+1)!}.
\]
Convexity of $v\mapsto(S-v)_+$ gives $2H_m\le H_j+H_x$. Hence the
leading terms cancel in the sum of the nonnegative differences:
\[
 0\le\sum\big[(S-j)_++(S-x)_+-2(S-m)_+\big]=o(S^{n+1}).
\]
For $S=(k+ak/W)/2$, each vector counted by $e_k$ satisfies
$j<k<S<ak/W\le x$ and so contributes $\min(S-j,x-S)\ge(a/W-1)k/2$.
Since all summands are nonnegative, $e_k=o(k^n)$.

In a local frame of the free family of Lemma~\ref{lem:two-sheets}, a
minor realizing the central rank remains nonzero for $|t|<\varepsilon_k$.
The target dimension is constant, so the moving cokernel has dimension
at most $e_k$.
\eproof

\bproof[Proof of Theorem~\ref{s1:cone-gap} at equality]
\phantomsection\label{lem:punctured-bound}
Suppose that $o$ is singular on $X$ and $\alpha_C=q_n$. We first show
that $X\setminus\{o\}$ is smooth. Recall that $q_n$ increases strictly
from $q_2=1/2$ to $2/e$: for $x>1$ and $t=1/(x-1)$ we have
$\frac{d}{dx}[x\log(1-1/x)]=t-\log(1+t)>0$.

At $P\ne o$ we first split off a smooth factor. As in the proof of
Lemma~\ref{gap:initial-transfer}, choose positive integer weights preserving
homogeneity of the defining equations of $X$. For the resulting action
$D_t$ choose a coordinate $f$ with $f(P)\ne0$, and let $\deg f$ be its
integer weight. Take the branch of
$1+u=(f/f(P))^{1/\deg f}$ equal to one at $P$. For $S=\{f=f(P)\}$,
the map $x\mapsto(D_{(1+u)^{-1}}x,u)$ identifies $(X,P)$ with
$(S,P)\times(\C,0)$, with inverse $(q,u)\mapsto D_{1+u}q$. If $P$
were singular, the slice $S$ would be normal and singular, of dimension
$m=n-1\ge2$ since normal curves are smooth. A general projection of $S$
gives two arcs as above. Taking $s=b=1$ and $\lambda=(m-1)/m$ in
\eqref{eq:two-point-local} gives $\alpha_C\le2((m-1)/m)^m=q_{n-1}<q_n$.

\smallskip
Choose minimal homogeneous coordinates $Z=(Z_j)$ of weights $w_j$ as in
Lemma~\ref{s2:smooth}. Let $w$ be the smallest weight such that the
coordinates $y=(Z_j)_{w_j\le w}$ have no common zero on the link, and
write $Z=(y,z)$. Since $|y|$ has a positive minimum on the link,
dilation gives $|y|\ge cr^w$ for $r\le1$. Each remaining coordinate
satisfies $|Z_j|\le Cr^{w_j}\le C'|y|^{w_j/w}$ with $w_j>w$. Thus every
limiting secant direction at $o$ lies in $\{z=0\}$.

The map $y$ is injective. Indeed, two distinct points with the same
image would both lie off $o$ and hence be smooth. A contracting integral
action diagonal in $Z$ would give two distinct arcs with the same
projection $y(t)$. Since $w_j/w>1$ for every omitted coordinate, we
could take $s=0$ and $1<b<n$ sufficiently close to one in
\eqref{eq:two-point-local}, contrary to $\alpha_C=q_n$.

\smallskip
The jet estimate implies $w\le W$. By minimality of $w$, some point $P$
on the link has all coordinates of weight $<w$ zero. Dilation and the
phase flow define the holomorphic action
$\Phi_\zeta(Z)_j=e^{w_j\zeta/w}Z_j$ for $\zeta\in\C$.
Since $y(\Phi_\zeta P)=e^\zeta y(P)$, injectivity gives $\Phi_{2\pi i}P=P$.
Thus $w_j/w$ is integral whenever $Z_j(P)\ne0$. In the parameter $\tau=e^\zeta$
the orbit extends to a polynomial arc $\gamma$ through $o$, with
$y(\gamma(\tau))=\tau y(P)$ and $\gamma'(0)\ne0$.

To apply Lemma~\ref{v11:collision-rigidity} along $\gamma$, we need a
second sheet. Although $y$ is injective, a general linear projection
$\Pi$ of the full tuple $Z$ to $\C^n$ has degree at least two at $o$.
Its kernel misses the tangent directions at $o$ and is
transverse to $T_PX$. Thus $\Pi$ is finite at $o$, $\Pi\circ\gamma$ is
immersed there, and $\Pi$ has local degree one at a general point of
$\gamma$ since its differential is invertible at $P$. By conservation of
degree, the reduced inverse image
of $\Pi(\gamma)$ has a second branch through $o$. Normalization and a
finite base change give two arcs with the same projection, the first on
$\gamma$. Their points are smooth and distinct for $t\ne0$, and the
secant bound for $\Pi$ gives $b=1$.

Suppose $w>W$ and fix $W<a<w$. For each $k$ choose
$0<|t|<\varepsilon_k$ as in Lemma~\ref{v11:collision-rigidity}. At the
point $p$ of the first arc a weight-$w$ coordinate is nonzero and has
nonzero derivative along the orbit. On its transverse level set choose
$n-1$ centred embedding coordinates $u_i=Z_i-Z_i(p)$ as parameters.
Flowing the slice by $\Phi_\zeta$ gives local coordinates $(\zeta,u)$ in
which $f\in R_d$ has the form $e^{d\zeta/w}\sum_\beta c_\beta u^\beta$.

Since $p$ lies on the orbit of $P$, the return map $\Phi_{2\pi i}$ fixes $p$.
It preserves the slice and multiplies $u_i$ by $e^{2\pi i w_i/w}$
and $f$ by $e^{2\pi i d/w}$. Comparing coefficients on the slice gives
\[
 c_\beta\ne0\quad\Longrightarrow\quad d-\sum_i\beta_i w_i\in w\mathbb Z.
\]
For each $\beta$ at most $N=\lceil ak/w\rceil$ weights in $[0,ak)$
satisfy this congruence. Each contributes only one exponential in
$\zeta$, regardless of $\dim R_d$. For $|\beta|<k$, an arbitrary jet
of order $<k$ allows $k-|\beta|$ powers of $\zeta$ at $u^\beta$. Summing
over these independent coefficient spaces, we find that the cokernel
on the first sheet alone has dimension at least
\[
 \sum_{|\beta|<k-N}(k-N-|\beta|)=\binom{n+k-N-1}{n}
\]
for large $k$. Since $a/w<1$, this grows as a positive multiple of
$k^n$. Projection onto the first sheet induces a surjection of cokernels,
contradicting Lemma~\ref{v11:collision-rigidity}. Thus $w\le W$.

\smallskip
We can now obtain a double cover using only the low-weight coordinates.
The projectivized tangent cone at $o$ lies in the projective $y$-space
and has dimension $n-1$. It therefore misses the projectivized kernel
of a general projection of the $y$-coordinates to $\C^n$. The resulting
map $\pi$ is finite at $o$; let $D$ be its local degree. For a linear form $h$ in $Z$
separating a regular fibre, the Vandermonde argument of
Lemma~\ref{lem:hilbert-density} gives $D\binom{n+k-1}{n}$ independent
products $h^j\pi^\beta$, $j<D$, $|\beta|<k$. Since the coordinates of
$y$ have weights at most $W$, all these products lie in $R_{<kW+C_h}$.
It follows that $D\le\alpha_C W^n=2$. Singularity of $o$ on $X$ gives
$D\ge2$, so $D=2$.

Put $A=\C\{\pi_1,\ldots,\pi_n\}$. The fraction field of
$\mathcal O_{X,o}$ is quadratic over $\operatorname{Frac} A$. Finiteness
and normality make $\mathcal O_{X,o}$ the integral closure of $A$ in
this field. Factoring out squares in the factorial ring $A$ gives a
field generator $u=\sqrt g$ with $g\in A$ square-free. For integral
$a+bu$, trace and norm give $2a,a^2-b^2g\in A$, hence $a,b^2g\in A$.
Any pole of $b$ would persist in $b^2g$ since $g$ is square-free.
Thus $b\in A$, and the germ has equation $u^2=g(\pi)$.

A unit $g$ would be a square, and a linear term would make the germ
smooth. If $g$ had order at least three, then $|u|\le C|\pi|^{3/2}$.
The two roots over a general line, after a finite base change, would
give $\alpha_C<q_n$ by \eqref{eq:two-point-local} with $s=0$ and $b=3/2$.
Hence the quadratic part $g_2$ is nonzero and $u^2-g_2$ has rank at
least two.

Since the relation has order two, the classes of $\pi_1,\ldots,\pi_n,u$
form an analytic cotangent basis. The analytic and algebraic cotangent
spaces agree, both being the space of linear forms modulo the linear
parts of the defining polynomials. Thus there are $n+1$ minimal
generators $Z_i$. Their height-one prime ideal of relations is generated
by an irreducible polynomial $F$. Each dilation takes $F$ to a scalar
multiple of itself, so $F$ is homogeneous for the native grading.

Lift the $Z_i$ to convergent series in $(\pi,u)$. Their independent
linear parts give an analytic coordinate change taking $(F)$ to
$(u^2-g)$. The generators then differ by a unit, so $F_2$ agrees with
$u^2-g_2$ up to an invertible linear substitution and a nonzero scalar.

\smallskip
It remains to recover the native weights. The rank bound on $F_2$
first implies that no $Z_i$ has weight greater than $w$. Indeed, the
zero set of $F_2$ spans the ambient space and has a
dense smooth locus. At each smooth point the implicit function theorem
applied to $t^{-2}F(tZ)$ at $t=0$ gives a family of zeros $Z(t)$, so
$tZ(t)$ traces an arc on $X$ in the prescribed direction. Thus each
coordinate is nonzero on some limiting secant direction. Since all such
directions lie in $\{z=0\}$, every weight $w_i$ satisfies $w_i\le w\le W$.

Fix a monomial order and let $Z^\nu$ be the leading monomial of $F$.
Division preserves weight, so the monomials not divisible by $Z^\nu$
form a homogeneous basis of $R$. Group them by the first index $i$
whose exponent is below $\nu_i$. For each of the $\nu_i$ choices,
the earlier exponents are bounded below by the corresponding $\nu_j$
and the later ones are unrestricted. This translated orthant contributes
$s^n/(n!\prod_{j\ne i} w_j)$ monomials below weight $s$ to leading order.
Summing and applying \eqref{eq:gap-native-hilbert} gives
$\alpha_C=D_F/\prod_i w_i$, where $D_F=\sum\nu_iw_i$ is the weight of $F$.

Put $a_i=w_i/W\le1$. A cross term of $F_2$ gives $D_F=w_i+w_j$ for
$i\ne j$. If there are only squares, rank at least two gives
$D_F=2w_i=2w_j$ for distinct indices, hence the same identity. Since
$\alpha_C W^n=2$,
\[
 2\prod_l a_l=D_F/W=a_i+a_j\ge2a_i a_j\ge2\prod_l a_l .
\]
Equality gives $a_i(1-a_j)+a_j(1-a_i)=0$, so $a_i=a_j=1$ by positivity.
Equality in the product bound forces $a_l=1$ for all $l$. Every term
of $F$ therefore has weight $2W$ and ordinary degree two. The form is
nondegenerate, since a nonzero kernel vector would be a singular point
off the vertex.
In suitable linear coordinates the native ring and dilation are
\begin{equation}\label{eq:standard-cone}
 R=\C[Z_0,\ldots,Z_n]/(\textstyle\sum_i Z_i^2),\qquad
 \delta_t Z=t^{n/(n-1)} Z .
\end{equation}
\eproof

\bcorollary\label{v12:surface-metric}
In the setting of Theorem~\ref{s1:cone-gap}, suppose that $n=2$ and that
$o$ is singular on the affine variety $X$. If $\alpha_C=1/2$, then $C$ is
holomorphically isometric to the flat cone $\C^2/\{\pm I\}$.
\ecorollary
\bproof
A linear change of coordinates puts \eqref{eq:standard-cone} in the
form $ac=b^2$, with all weights equal to two. The map
$Q(u,v)=(u^2,uv,v^2)$ is a double cover away from the origin: on
$a\ne0$ the local inverses are $u=\pm\sqrt a$, $v=b/u$, and similarly
on $c\ne0$. It intertwines ordinary dilations with the native ones,
so $r\circ Q$ is positive off the origin and homogeneous of degree one.
Radial projection from $\widetilde Y=Q^{-1}(Y)$ to $S^3$ has continuous
inverse $\xi\mapsto\xi/r(Q(\xi))$. Thus $\widetilde Y$ is simply connected,
and $Q|_{\widetilde Y}$ is the universal cover of $Y$.

As a noncollapsed limit of real four-manifolds with $\Ric\ge0$,
$(C,d_C,\mu)$ is $\mathrm{RCD}^*(0,4)$ \cite[Theorem~1.2(i)]{DPGnc}.
Since $d\mu=r^3\,dr\,d\mu_Y$, the cone criterion
\cite[Theorems~1.1--1.2]{KettererCone} gives $\mathrm{RCD}^*(2,3)$ on
$Y$. The lifted length metric and measure on $\widetilde Y$ inherit
this bound \cite[Theorem~1.1]{MWCover}. Bonnet--Myers gives
$\operatorname{diam}\widetilde Y\le\pi$, so the converse cone criterion
gives $\mathrm{RCD}^*(0,4)$ on $C(\widetilde Y)$.

By the cone distance formula the radial covering is a local isometry
off the vertex. The lifted cone measure therefore agrees with Hausdorff
measure there, and neither measure charges the vertex. Counting both
sheets gives density $2\alpha_C=1$ at the vertex. By
\cite[Corollary~1.7]{DPGnc} every tangent there is Euclidean. Since
the lifted cone is its own tangent by dilation, it is isometric to $\R^4$.

The deck involution is a Euclidean isometry fixing the origin. It acts
freely away from the origin, so it has no $+1$ eigenvector and must
equal $-I$. The distance on $Y$ is the minimum of the distances between
lifts, by path lifting. The cone distance formula therefore identifies
$C$ isometrically with the metric quotient $\R^4/\{\pm I\}$.

On the flat punctured cone the limiting complex structure is parallel
\cite[Remark~2.1 and Claim~2.1 in the proof of Proposition~2.5]{LS1}.
Its lift is constant and orthogonal. Unitary coordinates thus give a
holomorphic isometry of the punctured cone with
$(\C^2\setminus\{0\})/\{\pm I\}$. The isometry extends to the vertex by
completion, and normality extends the holomorphic map and its inverse.
\eproof

\section{Global coordinates}\label{sec:global-coordinates}\label{sec:global}\label{tr:global}

\btheorem\label{s1:global-from-cones}
Suppose that $\Ric_g\ge0$ and $\alpha>0$.
\begin{enumerate}
\item If $\alpha>1/2$ and every affine blowdown is isomorphic to $\C^n$, then $M$ is biholomorphic to $\C^n$.
\item If $g$ is Ricci-flat and one affine blowdown is isomorphic to $\C^n$, then $M$ is holomorphically isometric to Euclidean $\C^n$.
\end{enumerate}
\etheorem

Liu--Sz\'ekelyhidi construct global coordinates from charts on almost
Euclidean balls by a three-annulus argument
\cite[Lemma~2.4 and proof of Proposition~2.6]{LS1}. Here we start with
coordinates on a blowdown. Since holomorphic approximation on $M$ is not
automatic \cite[Remark~14]{LS2}, we lift the real and imaginary parts
harmonically and construct their conjugates by a decay estimate.
The limits of the normalized maps give properness and degree one. The
sum of the coordinate weights controls the Jacobian and rules out
exceptional fibres.

\subsection{Harmonic conjugates and subquadratic modes}
Write $m=2n$ and let $r$ denote distance from $p$ on $M$ or from the
vertex $o$ on a cone. Unless a centre is indicated, $B_t$ is the ball
of radius $t$ about $p$ or $o$ in the metric under consideration. For a
possibly vector-valued function or a one-form $v$ let
$J_v(t)=\operatorname{av}_{B_t}|v|^2$,
where we average with respect to the corresponding volume measure. By stability
\cite[\S1.1]{MWCover}, every measured blowdown of $M$ is
$\mathrm{RCD}^*(0,m)$. Its link $Y$ is therefore $\mathrm{RCD}^*(m-2,m-1)$
and admits a real orthonormal eigenbasis $(\psi_j)$ of $L^2(Y,\mu_Y)$,
$-\Delta_Y\psi_j=\lambda_j\psi_j$. Let $a_j$ be the nonnegative root of
$a_j(a_j+m-2)=\lambda_j$. We call $r^a\psi$ a \emph{harmonic mode of
degree $a$} if $a\ge0$, $0\ne\psi\in\operatorname{Dom}(\Delta_Y)$ and
$-\Delta_Y\psi=a(a+m-2)\psi$.

The cone energy splits into radial
and angular terms, the latter weighted by $r^{-2}$
\cite[Theorem~1.2(1), Proposition~4.28 and Corollary~5.9]{KettererCone}.
For $h$ harmonic on a ball about $o$, testing against radial multiples
of $\psi_j$ thus gives
$(r^{m-1}h'_j)'=\lambda_jr^{m-3}h_j$ for the coefficient
$h_j(r)=\int_Y h(r,y)\psi_j(y)\,d\mu_Y(y)$.
Finite energy at $o$ excludes the negative indicial root. Orthogonality
and polar integration now give
\begin{equation}\label{eq:global-cone-expansion}
 h=\sum c_j r^{a_j}\psi_j,\qquad
 a_j\ge0,\qquad J_h(t)=\sum b_j t^{2a_j},\quad b_j\ge0 .
\end{equation}
Conversely, each $r^{a_j}\psi_j$ is harmonic even at the vertex: the
boundary term at $r=t$ is $O(a_j t^{a_j+m-2})\to0$ as $t\downarrow0$.

We return to $M$. A harmonic conjugate of a real harmonic function $f$
is a primitive of $-df\circ J$. To construct one we measure how closely
this form can be approximated by gradients of harmonic functions. For
any one-form $u\in L^2(B_R)$ set
\[
 e_u(t)=\inf\{J_{u-dk}(t):\Delta k=0\ \text{on }B_t\},\qquad 0<t\le R.
\]

\blemma\label{tr:conjugates}
Assume the hypotheses of Theorem~\ref{s1:global-from-cones}(1).
For every $0<\eta<1$ there is an $R_0=R_0(M,g,p,\eta)$
such that for every $R\ge R_0$ and every coclosed Hodge-harmonic
one-form $u\in L^2(B_R)$,
\[
 e_u(R/2)\le 2^{-2(1-\eta)}e_u(R).
\]
\elemma
\bproof
The space of harmonic gradients in $L^2(B_R)$ is closed: if the gradients
are Cauchy, interior estimates make the primitives normalized at $p$
locally uniformly Cauchy, with harmonic limit realizing the limiting
gradient. Subtract the orthogonal projection of $u$ onto this space.
The residual is still coclosed and Hodge-harmonic, and $e_u(t)$ is
unchanged for $t\le R$ since the primitive restricts to each smaller ball.

Fix $\eta$ and suppose the estimate fails along $R_i\to\infty$.
Pass to $g_i=R_i^{-2}g$. For one-forms $v$ we have
$J^{g_i}_v(t)=R_i^2 J^g_v(R_it)$, and the same scaling holds for $e_v$.
In this proof, after rescaling, balls and averages on $M$ are taken in
$g_i$. Normalize the nonzero residuals so that $J_{u_i}(1)=e_{u_i}(1)=1$.
Then $J_{u_i}(1/2)\ge e_{u_i}(1/2)>2^{-2(1-\eta)}$.
Pass to a measured blowdown. Bochner's formula
$\frac12\Delta|u_i|^2=|\nabla u_i|^2+\Ric_i(u_i,u_i)$ and the mean
value inequality \cite[Theorem~2.1]{LiSchoen} bound $u_i$ on interior
balls. A cutoff in this identity also bounds $\nabla u_i$ in $L^2$ there.
On overlapping dyadic annuli we approximate $r_i^2/2$, where
$r_i=d_{g_i}(p,\cdot)$, by smooth functions $\sigma_i$. The estimates of
\cite[(4.1), proof of Proposition~15]{LS2} rescale to give
$\|\sigma_i-r_i^2/2\|_\infty\to0$, $|\nabla\sigma_i|\le C$, and
\[
 A_i=\nabla^2\sigma_i-g_i\longrightarrow0,\qquad
 \nabla\sigma_i-r_i\nabla r_i\longrightarrow0\quad\text{in }L^2 .
\]

By the product rule, $|u_i|^2$ on interior balls and $u_i(\nabla\sigma_i)$
on the annuli are locally bounded in $W^{1,2}$. Thus on a common
subsequence we have two scalar limits \cite[Theorem~4.2]{AH}:
\[
 U_i=|u_i|^2\longrightarrow U,\qquad
 H_i=u_i(\nabla\sigma_i)\longrightarrow H
 \qquad\text{strongly in }L^2_{\rm loc}.
\]
The gradient approximation and the interior bound on $u_i$ show that
the limits defining $H$ agree on overlaps and that $|H|\le Cr$ near $o$.

We first show that $H$ is harmonic and that orthogonality to harmonic
gradients forces $H=0$. With $\Delta=\operatorname{div}\nabla$ we have
\[
 \Delta H_i=\operatorname{div}\big(2A_i(u_i^{\sharp},\cdot)
                               -(\operatorname{tr}A_i)u_i\big).
\]
This follows by expanding the divergence using $d^*u_i=0$, the Bochner
equation for $u_i$, and $\operatorname{div}\nabla^2\sigma_i=d\Delta\sigma_i+
\Ric_i(\nabla\sigma_i,\cdot)$. On a ball compactly contained in one
annulus, let $w_i$ be the harmonic replacement of $H_i$. Testing with
$H_i-w_i\in W^{1,2}_0$ bounds $\|d(H_i-w_i)\|_2$ by the $L^2$ norm of the
one-form inside the divergence, which tends to zero. The uniform
Dirichlet Poincar\'e inequality gives $w_i\to H$ in $L^2$, so $H$ is
harmonic off $o$ by \cite[Corollary~4.5]{AH}. Since $m\ge4$, radial
cutoffs with transition in $B_{2t}\setminus B_t$ have energy
$O(t^{m-2})\to0$. Caccioppoli's inequality and cutoff approximation
extend the bounded harmonic function $H$ weakly across $o$.

Fix a mode $h=r^{a_j}\psi_j$ on $B_2(o)$. By \cite[Corollary~4.12]{AH},
there are harmonic $h_i$ converging strongly to $h$ in $W^{1,2}$ on the
rescaled $B_{3/2}$, hence uniformly on $\overline B_1$ with bounded
gradients by interior estimates. For $b<1$ close to one, choose a smooth
cutoff $\chi_b(r^2/2)$ decreasing from one on $B_b$ to zero off
$B_{(1+b)/2}$. Define $\sigma_i$ on a slightly larger annulus so that
$\chi_b(\sigma_i)$ extends smoothly by constants at both ends. Testing
$d^*u_i=0$ with $\chi_b(\sigma_i)h_i$ and using orthogonality to $dh_i$
on $B_1$ gives
\[
 \left|\int -\chi_b'(\sigma_i)h_iH_i\right|
 =\left|\int (\chi_b(\sigma_i)-1)\langle u_i,dh_i\rangle\right|.
\]
By Cauchy--Schwarz and volume convergence, the limsup of the right-hand
side tends to zero as $b\uparrow1$. On the left, first let $i\to\infty$
with $b$ fixed. Angular integration in \eqref{eq:global-cone-expansion}
leaves only the $j$th coefficient of $H$, multiplied by
$\int -\chi'_b(r^2/2)r^{2a_j+m-1}\,dr$. This factor tends to one, since
$-\chi'_b(r^2/2)r\,dr$ is a probability measure concentrating at $r=1$.
Thus the coefficient vanishes, and hence $H=0$.

We next use $H=0$ to prove that $r^{-2}\operatorname{av}_{B_r}U$ is
nondecreasing. Indeed, for $0\le\phi\in C_c^\infty(B_1)$ set
\[
 E=\int\phi(|\nabla u_i|^2+\Ric_i(u_i,u_i))=\frac12\int U_i\Delta\phi.
\]
We have $d^*u_i=0$ and $d^*du_i=0$. Write $u=u_i$ in an orthonormal
frame. Integrating by parts and summing over $a,b$ gives
\[
 \int\phi\,\nabla_a u_b\,\nabla_b u_a
 =\int\nabla^2\phi(u,u)-\int\phi\,\Ric_i(u,u).
\]
Hence $\int\phi|du_i|^2=E-\int\nabla^2\phi(u_i,u_i)$. Since
$|du_i|^2\le2|\nabla u_i|^2$ and $\Ric_i\ge0$, this gives
$E+\int\nabla^2\phi(u_i,u_i)\ge0$.

Test with $\phi=\zeta(\sigma_i)$ extended by constants, where $\zeta\ge0$
varies on a single annulus and vanishes near $1/2$. The Hessian term
$\zeta''H_i^2$ tends to zero in $L^1$ by strong convergence. By polar
integration the pushforward of $U\mu$ under $s=r^2/2$ has a density
$Q(s)$. Using $A_i\to0$ and the gradient approximation, we obtain
\[
 \int [s\zeta''+(m/2+1)\zeta']Q\,ds\ge0 .
\]
Taking $-\zeta'$ to be any nonnegative test function on each annulus and
using a partition of unity gives $(sQ)'\ge(m/2+1)Q$ in distributions.
Thus $s^{-m/2}Q$ is nondecreasing, as is its average on $(0,s)$ with
weight $t^{m/2}\,dt$. This average is proportional to
$s^{-1-m/2}\int_0^sQ$, hence to $r^{-2}\operatorname{av}_{B_r}U$.
By exhaustion, $\int_{B_1}U\le\mu(B_1)$. Thus
$\lim_i J_{u_i}(1/2)=\operatorname{av}_{B_{1/2}}U\le1/4$, contrary to the
lower bound $2^{-2(1-\eta)}>1/4$.
\eproof

\blemma\label{lem:global-cone-modes}\label{framework:weights}\label{v10:weight-bound}
Assume the hypotheses of Theorem~\ref{s1:global-from-cones}(1) and set
$P=1/\alpha$. On each affine blowdown let $z:X\to\C^n$ be the
isomorphism given by the homogeneous coordinates of Lemma~\ref{s2:smooth},
with $z(o)=0$. Every nonconstant real harmonic mode of degree less than
two is a real linear combination of the real and imaginary parts of
the $z_j$. Their weights $d_j$ satisfy
\[
  1\le d_j\le P<2,\qquad \sum_j d_j\le n-1+P .
\]
On $M$, every real harmonic function of growth $O((1+r)^a)$, $0\le a<2$,
is the real part of a holomorphic function of the same growth.
\elemma
\bproof
The vertex of each affine blowdown is smooth. By
Lemma~\ref{bg:native-affine}, the coordinates $z_j$ are holomorphic
in the limiting charts on $\mathcal R_\varepsilon$. Homogeneity gives
$\int_{B_R}|z_j|^2=R^{2n+2d_j}\int_{B_1}|z_j|^2$ for every $R>0$, so
\cite[Proposition~10]{LS2} implies that the $z_j$ are harmonic and locally
Lipschitz. Fix $x$ with $z_j(x)\ne0$. The Lipschitz bound at the vertex
gives $t^{d_j}|z_j(x)|\le Ct\,r(x)$ as $t\downarrow0$, whence $d_j\ge1$.
Volume convergence gives $\alpha_C=\alpha$, so the smooth case of
Lemma~\ref{lem:hilbert-density} yields $\prod_j d_j=P$. In particular,
each $d_j\le P$, and expanding $\prod_j(1+(d_j-1))$ gives
$P\ge1+\sum_j(d_j-1)$.

Let $f=O((1+r)^a)$ be real harmonic on $M$. For $a<1$ the gradient
estimate gives constancy. Suppose $1\le a<2$. Hessian symmetry and the
K\"ahler identities make $u=-df\circ J$ coclosed and Hodge-harmonic, and
the gradient estimate gives $J_u(t)\le Ct^{2a-2}$ for large $t$. Choose
$0<\eta<2-a$. For fixed large $t$, iterating
Lemma~\ref{tr:conjugates} yields
\[
 e_u(t)\le2^{-2l(1-\eta)}J_u(2^lt)\to0
 \qquad (l\to\infty),
\]
since $a-1<1-\eta$. Projection on $B_t$ gives $dk_t=u$. Normalizing
by $k_t(p)=0$ makes the primitives agree on nested balls.
Integrating $|dk|=|df|\le C(1+r)^{a-1}$ along minimizing geodesics gives
$k=O((1+r)^a)$, and $dk=-df\circ J$ makes $f+\sqrt{-1}k$ holomorphic.

For a cone mode we must first construct approximate conjugates on the
rescaled manifolds. Let $f$ be a real mode of degree $0<a<2$ on a
blowdown along $R_i\to\infty$. Fix $S>0$ and $T=2^lS$. Applying
\cite[Corollary~4.12]{AH} on $B_{4T}(o)$ gives harmonic approximations
$f_i$ on $B_{2T}$ in $g_i=R_i^{-2}g$. Interior estimates and homogeneity
give $\limsup_i J_{df_i}(t)\le Ct^{2a-2}$ at $t=S,T$, with $C$ independent
of $S$ and $l$. For fixed $S,T$ even the smallest original radius $R_iS$
tends to infinity. Thus the scaling law for one-forms allows us to
iterate Lemma~\ref{tr:conjugates} for $u_i=-df_i\circ J$ from $T$ down
to $S$, obtaining
\[
 \limsup_i e_{u_i}(S)\le C(S/T)^{2(1-\eta)}T^{2a-2},
 \qquad 0<\eta<\min(1,2-a).
\]
The right-hand side tends to zero as $l\to\infty$. For fixed $S$, choose
a diagonal sequence along which $f_i\to f$ locally uniformly on $B_S$
and $e_{u_i}(S)\to0$. Project $u_i$ onto the harmonic gradients on $B_S$,
writing the projection as $dk_i$ with $k_i(p)=0$. Then
$J_{u_i-dk_i}(S)\to0$ and $\limsup_i J_{dk_i}(S)\le CS^{2a-2}$. Interior
estimates and the normalization at $p$ give a locally uniform
subsequential limit $k_S$ on $B_{S/2}$ with $|k_S|\le CS^a$.

In the converging holomorphic charts, $g_i\ge c g_{\rm E}$
\cite[proof of Lemma~8]{LS2}. In a Euclidean unitary frame diagonalizing
$g_i$, each squared covector component in the metric energy integral is
weighted by the product of the other $n-1$ eigenvalues. Thus Euclidean
energy is at most $c^{1-n}$ times metric energy. It follows that
$\bar\partial(f_i+\sqrt{-1}k_i)=\sqrt{-1}(dk_i-u_i)^{0,1}$ tends to zero
in Euclidean $L^2$ on compact subcharts. Local uniform convergence gives
$\bar\partial(f+\sqrt{-1}k_S)=0$ there in distributions.

The complement of $\mathcal R_\varepsilon$ has metric Hausdorff dimension
at most $m-2$ \cite[\S3, before (3.1)]{LS2}, so its image under the locally
Lipschitz map $z$ has zero $\mathcal H^{m-1}$ measure. Covering compact
pieces by balls with $\sum r_j^{m-1}\to0$ gives cutoffs with vanishing
$L^1$ gradient norm. Local boundedness thus extends the distributional
Cauchy--Riemann equations across the image. On nested balls the resulting
holomorphic functions differ by an imaginary constant, since they have
the same real part. Normalization at $o$ makes this constant zero. The
bound $|k_S|\le CS^a$ gives an entire completion of growth $O((1+r)^a)$.
By Lemma~\ref{s2:smooth} its monomials have weight at most $a<2$. As
each $d_j\ge1$ and the completion vanishes at $o$, only linear terms occur.
\eproof

\subsection{Construction of the global map}
Assume the hypotheses of Theorem~\ref{s1:global-from-cones}(1) and put
$P=1/\alpha$. We construct a holomorphic map $F:M\to\C^n$ whose
normalized limits on the affine blowdowns are biholomorphisms.

The gap between $P$ and $2$ in the degrees of harmonic modes gives a
three-annulus estimate. Fix $P<a<2$. For all sufficiently large $R$
and every harmonic function $h$ on $B_{2R}$,
\begin{equation}\label{tr:three}
 J_h(2R)\le2^{2a}J_h(R)\quad\Longrightarrow\quad
 J_h(R)\le2^{2a}J_h(R/2).
\end{equation}
Otherwise, take counterexamples along radii tending to infinity,
normalize by $J_h(R)=1$, and pass to a blowdown. Interior estimates,
harmonic stability \cite[Corollary~4.5]{AH}, and volume convergence give
a harmonic limit on $B_2(o)$ whose mean square satisfies $J(1)=1$,
$J(1/2)\le2^{-2a}$ and, by exhaustion, $J(2)\le2^{2a}$. Cauchy--Schwarz
in \eqref{eq:global-cone-expansion} gives $1\le J(1/2)J(2)\le1$.
Equality forces all nonzero modes to have the same degree, and
$J(2)=2^{2a}$ makes this degree $a$. This contradicts
Lemma~\ref{lem:global-cone-modes}.

Choose $P<D_0<D_1<2$ and fix $R_*$ large enough for \eqref{tr:three}
at $D_0$. Take a blowdown along $R_i=2^{k_i}R_*\to\infty$ and choose
homogeneous coordinates $z_1,\ldots,z_n$ as in
Lemma~\ref{lem:global-cone-modes}. Their real and imaginary parts are
harmonic on $B_4(o)$, so \cite[Corollary~4.12]{AH} gives harmonic lifts
on the rescaled $B_3$,
that is, on $B_{3R_i}$ in $g$. Subtract their values at $p$. On the cone,
for each real unit coefficient vector the corresponding combination
satisfies $J(1)>0$ and $J(2)\le2^{2P}J(1)$ by
\eqref{eq:global-cone-expansion}. Both Gram matrices converge. Since
$P<D_0$, compactness of the coefficient sphere implies that for all
large $i$ the lifts are independent and every linear combination satisfies
doubling at $D_0$ from $R_i$ to $2R_i$.

Iterate \eqref{tr:three} inwards. Unique continuation preserves
independence on $B_{R_*}$. Orthonormalize there with respect to the
averaged $L^2$ inner product. Since doubling holds on the entire span,
each new function satisfies $J(2^jR_*)\le2^{2jD_0}$ for $0\le j\le k_i+1$.
Interior estimates and a diagonal limit give $2n$ global real harmonic
functions of growth $O((1+r)^{D_0})$, orthonormal on $B_{R_*}$ and
vanishing at $p$. Complete them holomorphically by
Lemma~\ref{lem:global-cone-modes}, normalizing their conjugates at $p$.
On the complex span of the completions, the real-part map has real rank
at least $2n$, so the span has complex dimension at least $n$. Choose
$n$ completions linearly independent over $\C$, denoted by
$f_1,\ldots,f_n$, and set $F=(f_1,\ldots,f_n)^t$.

To allow for different growth rates in different directions, set
$A_R=\operatorname{av}_{B_R}FF^*$.
For every nonzero complex row vector $v$, independence and the identity
theorem give $vA_Rv^*=\operatorname{av}_{B_R}|vF|^2>0$. Thus
$F_R=A_R^{-1/2}F$ has Gram matrix $I$ on $B_R$. The real and imaginary
parts of $vF$ satisfy doubling at $D_1$ beyond the threshold in
\eqref{tr:three}, uniformly in $v$. Indeed, the contrapositive would
propagate any failure to all larger dyadic scales, contradicting
$D_0$ growth.

Given any $R_i\to\infty$, pass to a measured blowdown along a subsequence.
This need not be the cone used to construct $F$. Write $z$ for a tuple of
homogeneous coordinates on this limit as in Lemma~\ref{lem:global-cone-modes}.
In $g_i=R_i^{-2}g$, normalization on $B_1$ and doubling give
$J_{F_{R_i}}(t)\le Ct^{2D_1}$ for $t\ge1$. By interior estimates and
volume convergence, a further subsequence converges locally uniformly
to a map of growth $O((1+r)^{D_1})$ vanishing at $o$ and with Gram
matrix $I$ on $B_1(o)$. The limit is holomorphic in the converging
charts and hence everywhere by the cutoff argument above. Since
$d_j\ge1$ and $D_1<2$, Lemma~\ref{s2:smooth} gives the limit in the
form $Lz$ for a complex matrix $L$. Its Gram matrix is nonsingular, so
$L$ is invertible.

\subsection{Properness, degree one and rigidity}
\bproof[Proof of Theorem~\ref{s1:global-from-cones}]
In case (1), let $F$ be the map just constructed. There is a constant
$c>0$ such that $|F_R|\ge c$ on $\partial B_R$ for all large $R$.
Otherwise we could choose $R_i\to\infty$ and
$x_i\in\partial B_{R_i}$ with $F_{R_i}(x_i)\to0$. Passing to a common
subsequence gives $F_{R_i}\to Lz$ and $x_i\to x$ with $d_C(o,x)=1$.
Local uniform convergence would give $Lz(x)=0$, whereas $Lz$ vanishes
only at $o$.

To undo the normalization, let $h=vF$ for a complex row vector $v$.
Since $h(p)=0$ and the components of $F$ are independent,
$v\mapsto\sup_{B_1}|dh|$ is a norm. Caccioppoli's inequality on $B_R$
and the mean value inequality for the subharmonic function $|dh|^2$
on $B_{R/2}$ give
\[
 c_1|v|\le\sup_{B_1}|dh|\le C R^{-1}(vA_Rv^*)^{1/2}.
\]
Thus $A_R\ge c_2 R^2 I$. For $R=d(p,x)$ large, the lower bound on the
sphere yields $|F(x)|=|A_R^{1/2}F_R(x)|\ge c_3R$. Completeness now
implies that $F$ is proper.

We compute the degree in a converging holomorphic chart away from the
vertex. Fix a subsequence along which $F_{R_i}\to Lz$ in the rescaled
metrics $g_i=R_i^{-2}g$. Below, $B_{R_i}=B_g(p,R_i)=B_{g_i}(p,1)$.
Since $\mathcal R_\varepsilon$
is dense and $Lz(o)=0$, choose $y\in\mathcal R_\varepsilon\cap B_1(o)$
with $0<|q|<c/2$, where $q=Lz(y)$. Take $y_i\to y$ and converging
holomorphic charts $\xi_i\to\xi$, centred at $y_i$ and $y$, on balls
of fixed radius $2\rho$ about these points, with
$\overline B_C(y,2\rho)\subset (\mathcal R_\varepsilon\cap B_1(o))\setminus\{o\}$.

Since $|\xi|$ has a positive minimum on $\partial B_C(y,\rho)$, the
images of the corresponding spheres under $\xi_i$ stay a fixed distance
from zero. As the charts are open embeddings, a fixed Euclidean ball
$W$ about zero satisfies $\overline W\subset\xi(B_C(y,\rho))$ and
$\overline W\subset\xi_i(B_{g_i}(y_i,\rho))$ for all large $i$. Moreover,
for some $\delta>0$ independent of $i$,
\[
 B_{g_i}(y_i,\delta)\subset V_i:=\xi_i^{-1}(W)
 \Subset B_{g_i}(y_i,\rho)\subset B_{R_i}.
\]
Indeed, $d_{g_i}(x_i,y_i)\to0$ implies $\xi_i(x_i)\to0$. By compactness
and injectivity of $\xi$, the maps $F_{R_i}\circ\xi_i^{-1}$ converge
uniformly on $\overline W$ to the biholomorphism $Lz\circ\xi^{-1}$.
For large $i$ the straight-line homotopy avoids $q$ on $\partial W$, giving
local degree one over $q$.

Every preimage of $q$ in $\overline B_{R_i}$ lies in $V_i$ for large $i$:
otherwise a limit of preimages outside $V_i$ would be at distance at
least $\delta$ from $y$ and still map to $q$ under $Lz$. Excision
and homotopy along $[q,0]$, which misses $F_{R_i}(\partial B_{R_i})$, give
\[
 1=\deg(F_{R_i},V_i,q)=\deg(F_{R_i},B_{R_i},q)
  =\deg(F_{R_i},B_{R_i},0).
\]
Properness places the common zero fibre $F_{R_i}^{-1}(0)=F^{-1}(0)$
inside $B_{R_i}$ for large $i$. As $A_{R_i}^{-1/2}$ preserves orientation,
$F$ has global degree one.

For the Jacobian we need the growth of the determinant of $A_R$, rather
than separate bounds for its eigenvalues. Along a subsequence with
limit $Lz$, set $G=\operatorname{av}_{B_1}zz^*$ and
$D=\operatorname{diag}(2^{d_j})$. Since $z(\delta_2 x)=Dz(x)$, the Gram
matrices of $F_{R_i}$ on the rescaled balls of radii one and two tend to
$LGL^*$ and $LDGDL^*$, respectively. The common normalization cancels
in the ratio of their determinants, giving
\[
 (\det A_{2R_i}/\det A_{R_i})^{1/2}\longrightarrow \det D
 =2^{\sum d_j}\le2^{n-1+P}.
\]
Every sequence $R_i\to\infty$ admits such a subsequence. Fix
$P-1<\theta<1$. Then $(\det A_{2R}/\det A_R)^{1/2}\le2^{n+\theta}$
for all large $R$, and iteration gives $(\det A_R)^{1/2}\le CR^{n+\theta}$
at dyadic radii. The same interior estimates for the normalized components
give $|dF_R|\le C/R$ on $B_{R/2}$. Passing from $F_R$ to $F$ multiplies
the wedge product of the component differentials by
$(\det A_R)^{1/2}$. Taking a dyadic $R$ between $2(1+r)$ and $4(1+r)$
and using the lower bound for $|F|$, we obtain
\begin{equation}\label{eq:global-jacobian-growth}
 |\Omega|_g\le C(1+r)^\theta\le C'(1+|F|)^\theta,
 \qquad \Omega=df_1\wedge\cdots\wedge df_n .
\end{equation}

It remains to exclude exceptional fibres. The critical locus is the
zero set of $\Omega$, so its image $Q$ is analytic by the proper mapping
theorem \cite[II, Theorem~8.8]{DemaillyBook} and has measure zero by
Sard's theorem. Each regular preimage contributes $+1$, so $F$ is
biholomorphic over $\C^n\setminus Q$. Every preimage of $q\in Q$ is
critical: since $F^{-1}(Q)$ is a proper analytic subset, points
arbitrarily close to a critical preimage map outside $Q$. A local
inverse at a distinct regular preimage would give two preimages of
such a value.

Suppose $Q\ne\varnothing$. Take a line $\ell=q+\C\xi$ through $q\in Q$
and a point outside $Q$. Since $\ell\cap Q$ is discrete, the inverse
image of $\ell\setminus Q$ is a connected Riemann surface. Its closure
is the union of those irreducible components of $F^{-1}(\ell)$ not
contained in $F^{-1}(Q)$ \cite[II, Corollary~5.4]{DemaillyBook}. The
surface is irreducible, so this closure is a single curve. Its finite
normalization is a Riemann surface
\cite[II, Corollary~7.7 and Theorem~7.12]{DemaillyBook}. The induced
map to $\ell$ is proper and has degree one off $Q$, so each fibre has
total multiplicity one. Composing its inverse with the normalization
map gives a holomorphic lift $\gamma:\C\to M$ with $F(\gamma(t))=q+t\xi$.

The section of $\gamma^*K_M$ induced by $\Omega$ is nonzero over
$\ell\setminus Q$ but vanishes to some order $k\ge1$ at $0$, since every
preimage of $q$ is critical. The bundle $\gamma^*K_M$ has nonpositive
curvature by $\Ric_g\ge0$. Thus Poincar\'e--Lelong gives
\[
 \Delta\log|\Omega(\gamma(t))|^2_g\ge 4\pi k\delta_0.
\]
By Jensen's formula the circular mean of this logarithm on $|t|=T$ is
at least $2k\log T+O(1)$. On the other hand, $F(\gamma(t))=q+t\xi$ and
\eqref{eq:global-jacobian-growth} bound the same mean above by
$2\theta\log T+O(1)$. This contradicts $\theta<1\le k$. Hence $Q$ is
empty and $F$ is biholomorphic.

In case (2), the Ricci-flat rescalings are noncollapsed. Hence
Lemma~\ref{ext:end-regular-locus} (\cite[\S4, case~(A)]{EQHSKE})
identifies the smooth locus of the chosen affine blowdown with its
metric regular set. The smooth vertex therefore has a Euclidean tangent
cone. Since $\delta_s$ is a pointed isometry from $(C,d_C,o)$ to
$(C,s^{-1}d_C,o)$, the cone is its own tangent and is therefore
Euclidean. Volume convergence gives $\alpha=1$. Equality in
Bishop--Gromov comparison at every radius then makes $M$ Euclidean,
and its parallel complex structure is standard in a suitable
orthonormal frame.
\eproof

\section{Uniformization and the Ricci-flat endpoint}\label{sec:connections}\label{sec:global-results}

\bproof[Proof of Theorem~\ref{s1:uniformization}]
When $\alpha>q_n$, every blowdown has density $\alpha$ at its vertex,
so Theorem~\ref{s1:cone-gap} identifies every affine blowdown with
$\C^n$. As $q_n\ge1/2$, Theorem~\ref{s1:global-from-cones}(1) gives a
biholomorphism $M\to\C^n$. In the Ricci-flat case, a single such blowdown
suffices: part~(2) gives a holomorphic isometry $M\to\C^n$.
Example~\ref{s2:stenzel} shows that even the biholomorphic conclusion
can fail at $\alpha=q_n$.
\eproof

\bexample\label{s2:stenzel}\label{s3:sharpness}
For $n\ge2$, the smooth affine quadric
$Q^n=\{z\in\C^{n+1}:\sum_{j=0}^nz_j^2=1\}$ carries Stenzel's complete
nonflat Ricci-flat K\"ahler metric, with asymptotic volume ratio $\alpha=q_n$
and $H_n(Q^n;\Z)\cong\Z$.
\eexample

\bproof
The asymptotic cone of Stenzel's metric \cite{Stenzel} is the quadric
$C_Q=\{\sum_{j=0}^n z_j^2=0\}$ with its induced complex structure $J_Q$
and the standard $\mathrm{SO}(n+1)$-invariant Calabi--Yau cone metric
$g_Q$; see \cite[Proposition~5.9]{CH} for $n>2$ and
\cite[Remark~5.10]{CH} for $n=2$. To compute its density, we first
determine the weights of the ambient coordinates. The squared distance
from the vertex is $r^2=c|z|^{2a}$, where $a=(n-1)/n$ and $c>0$
\cite[\S\S5.4 and~5.6]{CH}. For the real Euler field $E_z=z$,
$\omega_Q=\frac{\sqrt{-1}}2\partial\bar\partial r^2$ gives
$g_Q(E,\cdot)=ar\,dr$. Hence $r\partial_r=E/a$, and the metric
dilation is $z\mapsto t^{1/a}z$. All coordinates have weight $w=1/a$.

On the punctured cone the limiting complex structure is $J_Q$ by the
smooth convergence on annuli. Thus the affine realization of
Lemma~\ref{bg:native-affine} and the standard quadric have the same
complex structure there. Both are normal, the latter by Serre's
criterion since its singular point has codimension $n\ge2$. Hartogs
extension identifies the rings of holomorphic germs at the vertex
compatibly with dilations. In either embedding, a germ of
weight $d$ is represented by the weight-$d$ part of any ambient power
series lifting it. This part is a polynomial since all weights are
positive. Thus we may count in $\C[C_Q]$.

Division by the monic quadratic in $z_0$ gives a unique representative
$P(z')+z_0Q(z')$, where $z'=(z_1,\ldots,z_n)$. Below weight $s$,
the two summands contribute the monomials in $z'$ of degree less than
$s/w$ and $s/w-1$, respectively. Each count is
$s^n/(n!w^n)+O(s^{n-1})$. By Lemma~\ref{lem:hilbert-density} the
vertex density is $\alpha_{C_Q}=2w^{-n}=q_n$, which by volume
convergence is the asymptotic volume ratio of $Q^n$.

Writing $z=x+\sqrt{-1}\,y$, we see that the equation of the smooth
quadric $Q^n$ is equivalent to $x\perp y$ and $|x|^2=1+|y|^2$. The map
\[
 TS^n\longrightarrow Q^n,\qquad
 (u,v)\longmapsto (1+|v|^2)^{1/2}u+\sqrt{-1}\,v,
\]
is a diffeomorphism with inverse $z\mapsto(x/|x|,y)$. The round metric
identifies $TS^n$ with $T^*S^n$. Retraction onto the zero section gives
$H_n(Q^n;\Z)\cong\Z$, excluding a biholomorphism with $\C^n$. As $Q^n$
is simply connected, this also excludes a complete flat metric.
\eproof

At $\alpha=q_n$ the equality case of Theorem~\ref{s1:cone-gap} identifies
the graded affine cone once we know that the vertex is singular. The
grading determines the radial field $r\partial_r$ and hence the Reeb
field $J_Q(r\partial_r)$ on the punctured quadric. To identify the
metric as well, we use uniqueness for this Reeb field in the Ricci-flat
case.

\bproposition\label{prop:critical-asymptotics}
If $\Ric_g=0$ and $\alpha=q_n$, the end of $M$ is polynomially
asymptotic to the standard Ricci-flat quadric cone $(C_Q,g_Q,J_Q)$.
There exist a compact set $K\subset M$, a diffeomorphism
$\Psi:\{z\in C_Q:r(z)>R_0\}\to M\setminus K$, and $\delta>0$ such that for $k\ge0$
\[
 |\nabla^k(\Psi^*g-g_Q)|_{g_Q}
 +|\nabla^k(\Psi^*J-J_Q)|_{g_Q}=O_k(r^{-\delta-k}),
 \qquad \nabla=\nabla_{g_Q}.
\]
\eproposition
\bproof
Let $C$ be any blowdown, with affine realization $\Phi:C\to X$.
If the affine vertex were smooth, Lemma~\ref{s2:smooth} would give
$X\cong\C^n$. By Theorem~\ref{s1:global-from-cones}(2), $M$ would
then be Euclidean, contrary to $\alpha=q_n<1$. Thus the vertex is
singular and has density $q_n$ by volume convergence. Theorem~\ref{s1:cone-gap}
gives a graded isomorphism $F:X\to C_Q$. By \eqref{eq:standard-cone},
$F\circ\Phi$ intertwines the dilations of $C$ with
$z\mapsto t^{n/(n-1)}z$, precisely the metric dilations of $g_Q$
computed in Example~\ref{s2:stenzel}.

By Lemma~\ref{ext:end-regular-locus}, $\Phi$ identifies the metric
regular set of $C$ biholomorphically with the smooth locus of $X$.
Differentiating the dilation identity shows that $F\circ\Phi$ carries
the radial field to $r\partial_r$. By holomorphicity, the transported
cone metric and $g_Q$ have the same Reeb field $J_Q(r\partial_r)$ on
$C_Q\setminus\{0\}$.
By uniqueness for this field \cite[Theorems~1.6 and~1.5(iii)]{EQHSKE},
we may postcompose $F\circ\Phi$ with a holomorphic automorphism of
$C_Q$ to obtain an isometry on the smooth loci, absorbing any constant
factor by $\delta_t^*g_Q=t^2g_Q$. The inverse extends by metric
completion to a pointed isometry $I_C:C_Q\to C$. In particular,
every blowdown is smooth away from its vertex.

We claim that $R^2|\mathrm{Rm}_g|$ is bounded for $R=d_g(p,\cdot)$.
Otherwise choose $x_i$ with $R_i=R(x_i)\to\infty$ and
$R_i^2|\mathrm{Rm}_g|(x_i)\to\infty$. In $g_i=R_i^{-2}g$ we have
$d_{g_i}(p,x_i)=1$, so a subsequence of $x_i$ converges to a point
$y$ at unit distance from the vertex of a blowdown. Hence $y$ is smooth.

Bishop--Gromov comparison gives a lower volume ratio bound $\alpha$
at every centre and scale. Thus $v=\alpha\omega_{2n}/2$ is a strict
lower bound for the volume of any unit ball after rescaling.
Let $\varepsilon$ be the corresponding
Einstein regularity threshold in \cite[Theorem~2.11]{CN}. Choose
$a>0$ so small that, after dividing distances by $a$, the $2a$-ball
about $y$ lies within Gromov--Hausdorff distance $\varepsilon/2$ of
the Euclidean ball of radius two. With $a$ fixed, the corresponding
balls about $x_i$ in $a^{-2}g_i$ are within $\varepsilon$ of that
Euclidean ball for all large $i$. The regularity scale at $x_i$ in
$a^{-2}g_i$ is therefore at least one. By \cite[Definition~1.6]{CN},
$a^2R_i^2|\mathrm{Rm}_g|(x_i)\le1$, a contradiction.

Quadratic curvature decay and Euclidean volume growth allow us to apply
the Ricci-flat K\"ahler case of \cite[Theorem~1.2 and Remark~5.4]{EQSZ}.
This gives a chart $\Theta$ from the end of a blowdown $C$ to the end
of $M$ in which both $\Theta^*g$ and $\Theta^*J$ converge to the limiting
K\"ahler structure at a polynomial rate in all derivatives. Since $I_C$
is holomorphic off the vertex and preserves the metric and the vertex
distance, $\Psi=\Theta\circ I_C$ satisfies the required estimates.
\eproof

\bproof[Proof of Theorem~\ref{eq:endpoint}]
Suppose $\alpha=q_n$. Proposition~\ref{prop:critical-asymptotics}
gives an end chart $\Psi$ in which $\Psi^*g-g_Q$ and $\Psi^*J-J_Q$ decay
at a polynomial rate in all derivatives. The standard Calabi--Yau cone
of Example~\ref{s2:stenzel} carries a compatible parallel holomorphic
volume form. Once normalized, such a form is unique up to phase because
the punctured cone is connected.
By Lemma~\ref{ext:end-quadric-classification}, $M$ therefore carries an
asymptotically conical Calabi--Yau structure, and the classification
gives the stated models up to isometry and constant rescaling. In complex
dimension two, the hyper-K\"ahler rotation allowed in the classification
leaves the Riemannian metric unchanged.

Conversely, the Stenzel metric has $\alpha=q_n$ by
Example~\ref{s2:stenzel}. In complex dimension three, the
Candelas--de la Ossa metric is asymptotic to the same standard quadric
cone \cite[Example~4.4]{CH}, so volume convergence gives $\alpha=q_3$.
Constant rescaling does not change the asymptotic volume ratio.
\eproof

\appendix
\section{The measure and the homogeneous integral estimate}\label{app:cone-analysis}
\phantomsection\label{proof:measure}
\bproof[Proof of Lemma~\ref{bg:actual-measure}]
As in Section~\ref{sec:affine-gap}, the approximating metrics satisfy
$\Ric_{g_i}\ge0$. Fix the regularity parameter $\varepsilon_*$ of
Section~\ref{sec:geometry} and put $U=\Phi(\mathcal R_{\varepsilon_*})$ and
$S=X\setminus U$. By Lemma~\ref{bg:native-affine} the limiting charts
give the complex structure of $U\subset X_{\rm reg}$. We do not assume
that $U$ exhausts the smooth locus.
Locally, the $\delta$-neighbourhood of $S$ has volume $O(\delta^2)$
\cite[\S3, before (3.1)]{LS2}, so $\mu(S)=0$. By Bishop--Gromov, each
$\delta$-ball centred on $S$ has volume at least $c\delta^{2n}$.
Doubling the radii in a maximal disjoint packing thus covers $S$ locally
by $O(\delta^{2-2n})$ balls. Hence $S$ has locally finite $\mathcal H^{2n-2}$ measure.

Each embedding coordinate $z_j$ is holomorphic on $U$, and homogeneity
gives, for every $R>0$,
\[
 \int_{B(o,R)}|z_j|^2\,d\mu
 =R^{2n+2d_j}\int_{B(o,1)}|z_j|^2\,d\mu.
\]
Hence the $z_j$ are harmonic and locally Lipschitz
\cite[Proposition~10]{LS2}. The Hausdorff measure bound for Lipschitz
maps shows that embedded volume is locally bounded by $C\mu$. In any
relatively compact chart $z:V\to z(V)$ on $X_{\rm reg}$ given by a linear
projection, we likewise have $dV_z\le C\mu$, and $z(S\cap V)$ has locally
finite Euclidean $\mathcal H^{2n-2}$ measure.

\emph{The volume form on $U$.} On annuli about $o$, take converging
holomorphic charts $\xi_i\to\xi$ over $U$. After passage to a subsequence
and addition of pluriharmonic terms, the local K\"ahler potentials $u_i$
can be chosen to converge locally uniformly to $(\rho\circ\xi^{-1})/2$
\cite[proof of Proposition~5, before (3.7)]{LS2}. Thus $\rho$ is PSH
on $U\setminus\{o\}$. Since $(\xi_i)_*dV_{g_i}\rightharpoonup\xi_*\mu$
and $(Du_i)^n=\pi^{-n}n!\,(\xi_i)_*dV_{g_i}$, Bedford--Taylor continuity
\cite[Corollary~1.6]{Demailly} gives $(D\rho)^n=(2/\pi)^n n!\,\mu$ there.

To identify the density, write $(\xi_i)_*dV_{g_i}=e^{-\psi_i}dV_\xi$.
The weights $\psi_i$ are PSH by $\Ric_i\ge0$ and locally uniformly
bounded above by the inverse metric bound \cite[proof of Lemma~8]{LS2}.
The inequality $(-\psi_i)^+\le e^{-\psi_i}$ and the local volume bounds
give a uniform local $L^1$ bound. By PSH compactness a subsequence
converges almost everywhere to a PSH function $\psi_\xi$. To exclude
concentration, use this $L^1$ bound and the local bounds on $\|u_i\|_\infty$
in the weighted Chern--Levine--Nirenberg inequality
\cite[III, Proposition~3.11]{DemaillyBook}. For compact subcharts $K$
and $A>1$ we obtain
\[
 \int_{K\cap\{e^{-\psi_i}>A\}}e^{-\psi_i}\,dV_\xi
 \le \frac{\pi^n}{n!\log A}\int_K|\psi_i|(Du_i)^n
 \le \frac{C'_K}{\log A}.
\]
Truncating at $A$ and then letting $A\to\infty$ gives local $L^1$
convergence of the densities. Thus $\xi_*\mu=e^{-\psi_\xi}dV_\xi$.

Fix a projection chart $z:V\to z(V)$ as above. On $V\cap (U\setminus\{o\})$ put
$\psi=\psi_\xi+\log|\det(\partial z/\partial\xi)|^2$. These PSH weights
agree almost everywhere on overlaps by $d\mu=e^{-\psi}dV_z$ and satisfy
$\psi\le\log C$ almost everywhere since $dV_z\le C\mu$ on the whole chart.
The submean inequality and upper semicontinuity give both conclusions
pointwise.

If $o\in U$, choose such a chart about $o$ in $U$. Both $\rho$ and $\psi$
are bounded above near $o$, so the removable singularity theorem gives
PSH extensions with the original continuous value $\rho(o)=0$ and
$\psi(o)=\limsup_{x\to o,\,x\ne o}\psi(x)$. Cone scaling gives $\mu(\{o\})=0$.
Neither $e^{-\psi}dV_z$ nor $(D\rho)^n$ charges $o$, the latter since
$\rho$ is locally bounded. Thus both measure identities hold on $U$.

\emph{Extension across $S$.} Since $z(S\cap V)$ has locally finite
$\mathcal H^{2n-2}$ measure, the same upper bounds give PSH extensions
of $\rho$ and $\psi$ across $S$ in each projection chart
\cite[Theorem~12.1(c)]{HarveyLawson}. Again $\rho$ is unchanged by
continuity, and $\mu(S)=dV_z(S)=0$ gives $d\mu=e^{-\psi}dV_z$ in the chart.

It remains to exclude Monge--Amp\`ere mass on $S$. We first show that
$\psi(p)=-\infty$ for every $p\in S\cap X_{\rm reg}$. This time we take
a tangent cone of $X$ at $p$, rescaling the transported cone distance by
$s_i^{-1}$ for $s_i\downarrow0$. Since $p\notin U$, volume convergence
gives the following bound for the mass of its unit ball:
\[
 \lim_i s_i^{-2n}\mu(B(p,s_i))\le\omega_{2n}-\varepsilon_*.
\]
In the distances $d_C/s_i$, the maps $(z-z(p))/s_i$ are uniformly
Lipschitz. Their locally uniform subsequential limits vanish at the
vertex and are harmonic by the local $H^{1,2}$ bounds
\cite[Corollary~4.5]{AH}. In the link expansion, Lipschitz continuity
at the vertex and vanishing there exclude degrees below one, while
linear growth at infinity excludes higher degrees. Independence of the
$2n$ real limits would split off
$\R^{2n}$ \cite[proof of Claim~4.3 and Proposition~5.2]{LS1}.
The remaining factor would be a point by dimension. Noncollapsed
volume convergence would then give unit ball mass $\omega_{2n}$,
contrary to the bound above.

Along this subsequence, some real linear combination $h$ of the centred
coordinates with unit coefficient vector satisfies
$a_i=\sup_{B(p,4s_i)}|h|=o(s_i)$.
The gradient estimate \cite[Theorem~1.2]{HKX} for the positive harmonic
function $h+2a_i+s_i/i$, together with the local Sobolev-to-Lipschitz
property, gives
$\operatorname{Lip}_{B(p,s_i/2)}h\le\eta_i$ with $\eta_i>0$ and
$\eta_i\downarrow0$. Rotate the real target so that $h$ is the first
coordinate and stretch it by $1/\eta_i$. The maps remain uniformly
Lipschitz on $B(p,s_i/2)$, while Euclidean volume scales by $1/\eta_i$.
Thus
$\eta_i^{-1}dV_z\le C\mu$ there, or $\psi\le\log(C\eta_i)$ almost
everywhere. The submean inequality on a coordinate ball about $p$
inside $B(p,s_i/2)$ gives $\psi(p)\le\log(C\eta_i)$. Letting $i\to\infty$
proves the claim.

Thus $S\cap X_{\rm reg}$ is locally pluripolar. Normality and continuity
extend $\rho$ as a PSH function across $X_{\rm sing}$. The Monge--Amp\`ere
measure of a locally bounded PSH function charges neither exceptional
set \cite[Theorem~1.7 and Corollary~2.3]{DemAff}, so the identity
$\nu=(D\rho)^n=(2/\pi)^n n!\,\mu$ holds on $X$. The density formula on
$X_{\rm reg}$ and $\mu(X_{\rm sing})=0$ imply that proper analytic sets
are $\mu$-null. Cone scaling gives $\nu\{\rho<s\}=2^n\alpha_C s^n$.

\emph{The logarithmic potential.} The dilation and phase actions combine
to give the complex flow $z_j\mapsto e^{d_js}z_j$, whose generator is
nonzero off $o$ since $d_j>0$. In local holomorphic flow coordinates
$(s,w)$ on $X_{\rm reg}\setminus\{o\}$ we have
$\rho=e^{s+\bar s}p(w)$ with $p>0$. Convolution in the transverse
variables $w$ gives smooth PSH functions
$\rho_k=e^{s+\bar s}p_k(w)$ converging locally uniformly to $\rho$.
Taking the Schur complement of the $s\bar s$ entry in the complex
Hessian gives $\rho_k\partial\bar\partial\log p_k\ge0$. Thus
$v=\log\rho_k=s+\bar s+\log p_k$ is PSH, with $(Dv)^n=0$ since $Dv$
involves only the $n-1$ transverse variables. The chain rule gives
\[
 (DF(v))^n=n(F')^{n-1}F''\,dv\wedge d^cv\wedge(Dv)^{n-1}.
\]
For $F(v)=\log(\varepsilon+e^v)$ the coefficient on the right is
$\varepsilon/(\varepsilon+\rho_k)^{n+1}$ times that for $F(v)=e^v$.
Both compositions are PSH. Local uniform convergence of the potentials
and of this ratio gives the last identity in \eqref{eq:actual-cone-measure}
on $X_{\rm reg}\setminus\{o\}$. The locally bounded potentials extend
across $X_{\rm sing}\cup\{o\}$, and their Monge--Amp\`ere measures give
this set no mass.
\eproof

\phantomsection\label{proof:radenergy}
\bproof[Proof of the integral comparison \eqref{eq:a-ding}]
On $B=\{\rho<1\}$ let $v$ be continuous, $T$-invariant and PSH, with
zero boundary values and $L(\rho-1)\le v\le0$ for some $L>0$. For
$\varepsilon>0$ put
\[
 v_0=(n+1)\log\frac{\varepsilon+\rho}{1+\varepsilon},\qquad
 M_\varepsilon=\int_B(Dv_0)^n=\frac{2^n(n+1)^n\alpha_C}{(1+\varepsilon)^n}.
\]
With $\nu=(D\rho)^n$ and $E(a)=\frac1{n+1}\int_B a(Da)^n$, we claim that
\[
 \log\int_B e^{-v}\,d\nu\le \log\int_B e^{-v_0}\,d\nu
             +\frac{E(v_0)-E(v)}{M_\varepsilon}.
\]

Following Berman--Berndtsson \cite[\S2.4, (2.10)--(2.11)]{BB}, consider
a bounded PSH function $u$ on the product of $B$ with a disc, invariant
under $T$ in $x$. We show that $F(t)=-\log\int_B e^{-u(x,t)}\,d\nu(x)$
is subharmonic. The strictly PSH exhaustion $(1-\rho)^{-1}+|z|^2$ makes
$B$ Stein. Since $\nu$ is finite on $B$ and proportional to the admissible
measure $\mu$, \eqref{eq:disc-ext} applies to $h=1$ on any subdisc $D$
centred at $t_0$. Averaging the extension over $T$ does not increase
its weighted squared norm, by invariance and convexity. The average is
constant on phase orbits, hence on radial orbits by holomorphicity
along the complex flow. Letting $x$ tend radially to $o$ leaves a
holomorphic function $g(t)$ with $g(t_0)=1$. The extension estimate
and the submean inequality give
\[
 \fint_D|g|^2e^{-F}\,dA\le e^{-F(t_0)},
 \qquad \fint_D\log|g|^2\,dA\ge0.
\]
Jensen's inequality now yields $F(t_0)\le\fint_D F\,dA$. Fatou's lemma
gives upper semicontinuity, so $F$ is subharmonic.

\emph{Energy differences.} Put $v_1=v$. Since $v_0$ has bounded derivative
in $\rho$, increasing $L$ gives $H=L(\rho-1)\le\min(v_0,v_1)$ on $B$.
Both endpoints extend as PSH functions to $B'=\{\rho<2\}$ by pasting
with $H$ at their common boundary value zero.

For any bounded PSH functions $a,b$ on $B'$ equal to $H$ off $B$,
$a(Da)^n-b(Db)^n$ vanishes on $B'\setminus B$: although the extended
measures may charge $\partial B$, both weights vanish there. The compact
support of $a-b$ and decreasing approximation
\cite[Theorem~2.6 and Remark~2.9]{DemAff} justify integration by parts.
Factoring $(Da)^n-(Db)^n$ then gives
\[
 E(a)-E(b)=I(a,b):=\frac1{n+1}\sum_{j=0}^n\int_{B'}(a-b)(Da)^j(Db)^{n-j}.
\]
In particular, $a\ge b$ implies $E(a)\ge E(b)$. Replacing one factor
$Db$ by $Da$ changes the corresponding integral by
$-\int_{B'}d(a-b)\wedge d^c(a-b)\wedge T'\le0$, where $T'$ is the product
of the remaining factors. Thus the term with $j=0$ bounds the average:
\[
 I(a,b)\le\int_{B'}(a-b)(Db)^n.
\]

\emph{The connecting path.} On $B'\times\{0<s=\Re t<1\}$ let $\mathcal U$ be
the upper semicontinuous regularization of the supremum of all PSH
functions bounded above with endpoint upper bounds $v_0,v_1$. The strip
maximum principle bounds each competitor, hence $\mathcal U$, by the continuous
chord $(1-s)v_0+sv_1$. The PSH envelope on the regular locus extends
by normality to $\mathcal U$, which is therefore itself a competitor. The
family is invariant under imaginary translations and under $T$, so
the same holds for $\mathcal U$.

Write $\mathcal U_s=\mathcal U(\cdot,s)$ and $K=\|v_0-v_1\|_\infty$. The three
functions $H$, $v_0-Ks$ and $v_1-K(1-s)$ are competitors. Together
with the chord bound they imply $\mathcal U_s=H$ off $B$ and uniform
convergence to both endpoints. For each $x$, subharmonicity in $t$
and independence of $\Im t$ give convexity in $s$. The endpoint
barriers then bound all slopes between $-K$ and $K$.

Let $G$ be relatively compact in a regular product chart. If $w$ is PSH
on $G$, upper semicontinuous on $\overline G$ and $w\le\mathcal U$ on $\partial G$,
pasting $\max\{w,\mathcal U\}$ on $G$ to $\mathcal U$ elsewhere gives a competitor
since the modification is supported away from the ends of the strip.
Hence $w\le\mathcal U$ on $G$. Thus $\mathcal U$ is locally maximal on the regular
locus, so $(D\mathcal U)^{n+1}=0$ there by Bedford--Taylor \cite{BTCapacity}.
Local boundedness excludes mass on the analytic singular locus.

\emph{Affineness of the energy.} With $b=v_0$ pulled back to the
product, put
\[
 Q=(\mathcal U-b)\sum_{j=0}^n(D\mathcal U)^j(Db)^{n-j}.
\]
Projection to the strip is proper on the support of $Q$ since
$\mathcal U=b$ off $B$. Thus $D$ commutes with pushforward. The mixed
terms cancel, giving $DQ=(D\mathcal U)^{n+1}-(Db)^{n+1}=0$, where the last
term vanishes because $b$ depends only on $x$.

The pushforward of $Q$ is $(n+1)I(\mathcal U_s,b)$. Against a test area form
on the strip this follows by Fubini for decreasing smooth PSH
approximations in ambient product charts. The weighted products converge
on the product and on each slice, with uniformly bounded local slice
masses \cite[Theorems~2.2(b) and 2.6(b)]{DemAff}, so dominated convergence
applies. Thus $D_tE(\mathcal U_s)=0$, or $\partial_s^2E(\mathcal U_s)=0$ in distributions.
The slope bound, the formula for $I$ and the uniform mass bound on
$\overline B\subset B'$ give continuity up to the endpoints. Hence
$E(\mathcal U_s)=(1-s)E(v_0)+sE(v_1)$.

\emph{Comparison at $s=0$.} By \eqref{eq:actual-cone-measure}, both
$(Dv_0)^n$ and $e^{-v_0}d\nu$ are proportional to
$(\varepsilon+\rho)^{-n-1}d\nu$. Their common probability normalization
on $B$ is $dP=(Dv_0)^n/M_\varepsilon$. For $u=\mathcal U$ the subharmonicity
proved above and invariance under imaginary translations give convexity
of $F$ in $s$, with continuity at the endpoints by uniform convergence.

Both $\mathcal U_s-v_0$ and $\dot{\mathcal U}_{0+}$ vanish on $B'\setminus B$, including
$\partial B$. Divide the bound for $I(\mathcal U_s,v_0)$ by $sM_\varepsilon$
and let $s\downarrow0$. The uniform slope bound justifies passing to
the limit under the integral and differentiating $F$ from the right.
By affineness of the energy and convexity of $F$ we obtain \eqref{eq:a-ding}
from the inequalities
\[
 \frac{E(v_1)-E(v_0)}{M_\varepsilon}
 \le\int_B\dot{\mathcal U}_{0+}\,dP=F'(0+)\le F(1)-F(0).\qedhere
\]
\eproof

\section{Results cited in the introduction}\label{app:external-results}

We record the results used in the introduction, specifying the choice
of complex structure on a limit cone and the hypotheses needed at the
Ricci-flat endpoint. The two metric statements are due to Cheeger and
Colding \cite[(7.2) and Theorem~7.6]{CC96}, \cite[Theorem~5.9]{CC97}.

\blemma\label{ext:geo-metric-cone}
Let $(M^m,g)$ be complete and noncompact with $\Ric\ge0$ and Euclidean
volume growth. For any $p\in M$ and any sequence $R_i\to\infty$ there
is a pointed Gromov--Hausdorff convergent subsequence of $(M,R_i^{-2}g,p)$.
Every such limit is a metric cone $C(Y)$ based at its vertex, with $Y$
compact of diameter at most $\pi$. For $m\ge2$ the link is a length space.
\elemma

\blemma\label{ext:geo-volume-convergence}
Suppose that complete pointed $m$-manifolds $(M_i,g_i,p_i)$ with a
uniform Ricci lower bound converge to $(Z,d,p)$ in the pointed
Gromov--Hausdorff sense and that $\inf_i\Vol_{g_i}B(p_i,1)>0$.
For any sequence $q_i\in M_i$ converging to $q\in Z$ and any $s>0$,
\[
 \lim_{i\to\infty}\Vol_{g_i}B(q_i,s)=\mathcal H^m(B_Z(q,s)),
\]
where $\mathcal H^m$ is normalized to agree with Lebesgue measure on $\R^m$.
\elemma

The following formulation includes the chart and flow properties of
the construction in \cite[Theorem~1, Propositions~12 and~15, and \S4]{LS2}.

\blemma\label{ext:geo-ls-affine}
Let $(C,o)$ be a tangent cone at a point of a noncollapsed pointed
Gromov--Hausdorff limit of complete K\"ahler $n$-folds with a uniform
Ricci lower bound. Write $r=d_C(o,\cdot)$ and let $\delta_t$ denote
radial dilation by $t>0$. There is a homeomorphism
$\Phi=(z_1,\ldots,z_N):C\to X$ onto a normal affine variety
$X\subset\C^N$ of dimension $n$. The coordinates can be chosen
homogeneous, with $z_j(\delta_t x)=t^{d_j}z_j(x)$, $d_j>0$,
and $\Phi(o)=0$.

Fix $\varepsilon=\varepsilon(n)>0$ sufficiently small and set
\[
 \mathcal R_\varepsilon=\{x\in C:\lim_{s\downarrow0}s^{-2n}
 \mathcal H^{2n}(B_C(x,s))>\omega_{2n}-\varepsilon\}.
\]
The limiting charts and $\Phi$ can be obtained along a common approximating
subsequence. In these charts $\Phi$ maps $\mathcal R_\varepsilon$
biholomorphically onto an open subset of $X_{\rm reg}$. Liu's isometric
flow $\sigma_s$ \cite[Theorem~2]{LiuFlow} fixes $o$. Its generator on
$\mathcal R_\varepsilon\setminus\{o\}$ is $Jr\partial_r$
\cite[Proposition~15]{LS2}, and on $C$ the flow acts by
$z_j(\sigma_s x)=e^{id_js}z_j(x)$.
\elemma

For clarity, the uniform lower bound here need not be nonnegative.
To obtain the approximations used in \cite[\S3]{LS2}, let $(Z,q)$ be
the pointed limit and choose scales $\lambda_j\to\infty$ realizing $C$ at
$q$. If $q_i\to q$ and $\Ric_{g_i}\ge-Kg_i$, choose $i(j)$ so that
$(M_{i(j)},\lambda_j^2g_{i(j)},q_{i(j)})$ approximates $(Z,\lambda_jd,q)$
within $1/j$ on balls of radius $j$. The Ricci lower bound is now
$-K/\lambda_j^2$. The charts and the flow are obtained along a common
subsequence. On $\mathcal R_\varepsilon\setminus\{o\}$ the identity
$(Jr\partial_r)z_j=i(r\partial_r)z_j=id_jz_j$ gives the phase action,
which extends to $C$ by continuity.

If $Z=C$ is itself a metric cone, it is its own tangent cone at $o$
by radial dilation, so the lemma applies with $q=o$. In the nonnegative
Ricci case of Section~\ref{sec:geometry}, the given sequence already
satisfies the approximation hypotheses; no diagonal rescaling is needed.

For Ricci-flat limits we use the identification in
\cite[\S4, case~(A)]{EQHSKE}.

\blemma\label{ext:end-regular-locus}
Suppose $(C,d_C,o)$ is a metric cone obtained as a noncollapsed
pointed Gromov--Hausdorff limit of complete Ricci-flat K\"ahler
$n$-folds. Its metric regular set $\mathcal R$ consists of the points
at which every tangent cone is isometric to $\R^{2n}$. If
$\Phi:C\to X$ is the affine realization associated with this convergence,
then $\Phi|_{\mathcal R}$
is a biholomorphism onto the smooth locus of $X$. Equip $\mathcal R$
with the length distance of its smooth Ricci-flat K\"ahler metric.
Then the inclusion $\mathcal R\hookrightarrow C$ extends to an isometry
from the metric completion of $\mathcal R$ onto $(C,d_C)$.
\elemma

The final statement combines two results of Conlon and Hein
\cite[Proposition~1.6 and Theorem~C(1)]{EQCHClass}. The first supplies
the Calabi--Yau structure required by the second.

\blemma\label{ext:end-quadric-classification}
Let $(M,g,J)$ be a complete Ricci-flat K\"ahler manifold of real
dimension $2n\ge4$. Let $(C,g_0,J_0)$ be a Ricci-flat K\"ahler
cone with smooth compact connected link. Suppose there are a compact
set $K\subset M$, a diffeomorphism $\Psi:\{r>R_0\}\to M\setminus K$
and a number $\delta>0$ such that, for every $k\ge0$, the $k$th
covariant derivatives of $\Psi^*g-g_0$ and $\Psi^*J-J_0$ with respect
to $g_0$ are $O(r^{-\delta-k})$.

If $C$ admits a compatible parallel holomorphic volume form, then
$M$ admits an asymptotically conical Calabi--Yau structure with cone
$C$. For the standard quadric Calabi--Yau cone, the underlying Riemannian
manifolds are precisely the models in Theorem~\ref{eq:endpoint}, up to
isometry and constant rescaling.
\elemma

\par\bigskip
\begingroup\interlinepenalty=10000\hyphenpenalty=10000
\noindent\pdfbookmark[1]{Declaration of AI use}{ai-use}%
\textbf{Declaration of AI use.} We used ChatGPT to help develop and check the mathematical arguments and to edit the manuscript. We take full responsibility for the contents of this paper.\par
\endgroup

\begingroup\linespread{1.0}\selectfont

\endgroup


\begin{thebibliography}{CDL25}

\bibitem[AH18]{AH}
Luigi Ambrosio and Shouhei Honda.
Local spectral convergence in $\operatorname{RCD}^{*}(K,N)$ spaces.
\emph{Nonlinear Analysis} 177:1--23, 2018.
Result numbering refers to \href{https://arxiv.org/abs/1703.04939v1}{arXiv:1703.04939v1}
(PDF dated 5 November 2018).

\bibitem[BT82]{BTCapacity}
Eric Bedford and B.~A. Taylor.
A new capacity for plurisubharmonic functions.
\emph{Acta Math.} 149:1--40, 1982.

\bibitem[CC96]{CC96}
Jeff Cheeger and Tobias Holck Colding.
Lower bounds on Ricci curvature and the almost rigidity of warped products.
\emph{Ann. of Math. (2)} 144(1):189--237, 1996.

\bibitem[CC97]{CC97}
Jeff Cheeger and Tobias Holck Colding.
On the structure of spaces with Ricci curvature bounded below. I.
\emph{J. Differential Geom.} 46(3):406--480, 1997.

\bibitem[CN15]{CN}
Jeff Cheeger and Aaron Naber.
Regularity of Einstein manifolds and the codimension 4 conjecture.
\emph{Ann. of Math. (2)} 182:1093--1165, 2015.

\bibitem[CH13]{CH}
Ronan J. Conlon and Hans-Joachim Hein.
Asymptotically conical Calabi--Yau manifolds, I.
\emph{Duke Math. J.} 162:2855--2902, 2013. Result numbering here follows
\href{https://arxiv.org/abs/1205.6347v2}{arXiv:1205.6347v2}, 14 April 2014.

\bibitem[CH24]{EQCHClass}
Ronan J. Conlon and Hans-Joachim Hein.
Classification of asymptotically conical Calabi--Yau manifolds.
\emph{Duke Math. J.} 173(5):947--1015, 2024. Result numbering here follows
\href{https://arxiv.org/abs/2201.00870v1}{arXiv:2201.00870v1}, 3 January 2022.

\bibitem[Dem85]{DemAff}
Jean-Pierre Demailly.
Mesures de Monge--Amp\`ere et caract\'erisation g\'eom\'etrique des vari\'et\'es alg\'ebriques affines.
\emph{M\'em. Soc. Math. France (N.S.)} 19, 1985.

\bibitem[Dem93]{Demailly}
Jean-Pierre Demailly.
Monge--Amp\`ere operators, Lelong numbers and intersection theory.
In \emph{Complex Analysis and Geometry}, pages 115--193.
Plenum, New York, 1993.

\bibitem[Dem12]{DemaillyBook}
Jean-Pierre Demailly.
\emph{Complex Analytic and Differential Geometry.}
Author's online book, version of 21 June 2012,
\href{https://www-fourier.univ-grenoble-alpes.fr/~demailly/manuscripts/agbook.pdf}{available online}.

\bibitem[GZ12]{GZ12}
Qi'an Guan and Xiangyu Zhou.
Optimal constant problem in the $L^2$ extension theorem.
\emph{C. R. Math. Acad. Sci. Paris} 350:753--756, 2012.
\href{https://doi.org/10.1016/j.crma.2012.08.007}{doi:10.1016/j.crma.2012.08.007}.

\bibitem[HS25]{EQHSKE}
Max Hallgren and G\'abor Sz\'ekelyhidi.
Remarks on singular K\"ahler--Einstein metrics.
\href{https://arxiv.org/abs/2505.01943v1}{arXiv:2505.01943v1}, 2025.

\bibitem[HL14]{HarveyLawson}
F. Reese Harvey and H. Blaine Lawson, Jr.
Removable singularities for nonlinear subequations.
\href{https://arxiv.org/abs/1303.0437v2}{arXiv:1303.0437v2}, 6 March 2014.

\bibitem[Ket14]{KettererCone}
Christian Ketterer.
Cones over metric measure spaces and the maximal diameter theorem.
\href{https://arxiv.org/abs/1311.1307v3}{arXiv:1311.1307v3}, 8 October 2014.

\bibitem[LS84]{LiSchoen}
Peter Li and Richard Schoen.
$L^p$ and mean value properties of subharmonic functions on Riemannian manifolds.
\emph{Acta Math.} 153:279--301, 1984.

\bibitem[Liu19]{Liu}
Gang Liu.
On Yau's uniformization conjecture.
\emph{Cambridge J. Math.} 7:33--70, 2019.

\bibitem[LS18]{LS1}
Gang Liu and G\'abor Sz\'ekelyhidi.
Gromov--Hausdorff limits of K\"ahler manifolds with Ricci curvature bounded below.
\href{https://arxiv.org/abs/1804.08567v2}{arXiv:1804.08567v2},
2018; revised 19 May 2020.

\bibitem[LS21]{LS2}
Gang Liu and G\'abor Sz\'ekelyhidi.
Gromov--Hausdorff limits of K\"ahler manifolds with Ricci curvature bounded below, II.
\emph{Comm. Pure Appl. Math.} 74(5):909--931, 2021.
Result numbering refers to \href{https://arxiv.org/abs/1903.04390v2}{arXiv:1903.04390v2},
17 April 2019.

\bibitem[Ste93]{Stenzel}
Matthew B. Stenzel.
Ricci-flat metrics on the complexification of a compact rank one symmetric space.
\emph{Manuscripta Math.} 80:151--163, 1993.

\bibitem[SZ23]{EQSZ}
Song Sun and Junsheng Zhang.
No semistability at infinity for Calabi--Yau metrics asymptotic to cones.
\emph{Invent. Math.} 233(1):461--494, 2023. Result numbering here follows
\href{https://arxiv.org/abs/2208.05098v3}{arXiv:2208.05098v3}, 27 February 2023.

\bibitem[BB]{BB}
R. J. Berman and B. Berndtsson. The volume of K\"ahler--Einstein Fano
varieties and convex bodies. \href{https://arxiv.org/abs/1204.1308}{arXiv:1204.1308}.

\bibitem[DPG]{DPGnc}
G. De Philippis and N. Gigli. Non-collapsed spaces with Ricci curvature
bounded from below. \emph{J. \textnormal{\'E}c. polytech. Math.} 5 (2018), 613--650.
\href{https://doi.org/10.5802/jep.80}{doi:10.5802/jep.80}.

\bibitem[HKX]{HKX}
B. Hua, M. Kell and C. Xia. Harmonic functions on metric measure spaces.
\href{https://arxiv.org/abs/1308.3607v2}{arXiv:1308.3607v2}.

\bibitem[Liu16]{LiuFlow}
G. Liu. On the tangent cone of K\"ahler manifolds with Ricci curvature
lower bound. \href{https://arxiv.org/abs/1409.4471v3}{arXiv:1409.4471v3}.

\bibitem[MW]{MWCover}
A. Mondino and G. Wei. On the universal cover and the fundamental group
of an $\operatorname{RCD}^*(K,N)$-space.
\href{https://arxiv.org/abs/1605.02854}{arXiv:1605.02854}.

\end{thebibliography}
\end{document}